\documentclass{amsart}
\usepackage{cmap}
\usepackage{amsmath,amssymb,amsfonts,mathrsfs}
\usepackage[letterpaper,textwidth=5.75in,textheight=8.75in,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Theorem}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{claim}[theorem]{Claim}

\newcommand{\Imop}{\operatorname{Im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Corep}{\operatorname{Corep}}
\newcommand{\Vect}{\operatorname{Vect}}
\newcommand{\Rad}{\operatorname{Rad}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Os}{\mathscr{O}}

\newcommand{\M}{\mathscr{M}}

\newcommand{\Ctimes}{\mathbb{C}^{\times}}
\newcommand{\Gm}{\mathbb{G}_m}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}

\DeclareMathOperator{\St}{St}

\numberwithin{equation}{section}
\hypersetup{
  pdftitle={Minimal Hopf 2-cocycles for reductive algebraic groups},
  pdfsubject={Hopf 2-cocycles, affine algebraic groups and fiber functors}
}

\begin{document}

\title[Minimal Hopf $2$-cocycles for reductive groups]
{Minimal Hopf $2$-cocycles for reductive algebraic groups}

\keywords{Reductive groups, Hopf $2$-cocycles, fiber functors, equivariantization}

\begin{abstract}
Let $G$ be a reductive algebraic group over $\mathbb C$, possibly
disconnected. We prove that if $\Os(G)$ admits a minimal Hopf
$2$-cocycle, then $G^\circ$ is a torus. We deduce the same conclusion
when $G$ is the underlying group of a minimal pseudoinvolutive
cotriangular Hopf algebra, answering \cite[Question~7.2]{EG1} in this
setting. Combined with the classification for torus extensions in
\cite{G3}, this determines all minimal Hopf $2$-cocycles on $\Os(G)$
up to gauge equivalence.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Let $G$ be an affine algebraic group over $\mathbb C$. A Hopf $2$-cocycle
$J$ on the coordinate Hopf algebra $\Os(G)$ determines a cotriangular
structure
\[
 R^J:=J_{21}^{-1}*J
\]
on the twisted Hopf algebra $\Os(G)^J$. We say that $J$ is
\textbf{minimal} if the bilinear form $R^J$ is nondegenerate. Every Hopf
$2$-cocycle is gauge equivalent to the inflation of a minimal one from a
closed subgroup $H\subseteq G$, called its \textbf{support}. The subgroup
$H$ is determined up to conjugacy \cite[Theorem~3.1]{G1},
\cite[Theorem~4.1]{EGinv}.

The classification of Hopf $2$-cocycles for finite groups goes back to Movshev \cite{Mo}.
For connected nilpotent algebraic groups, see \cite{EG1,EG2,G1}.
The authors \cite[Question~7.2]{EG1} asked whether the identity
component of the reductive group underlying a minimal pseudoinvolutive
cotriangular Hopf algebra must be a torus. In the description of
\cite[Theorem~3.3]{EG1}, the form is $J_{21}^{-1}*R_c*J$, where
$c\in Z(G)$ satisfies $c^2=1$ and $R_c$ is defined in
Section~\ref{subsec:parity}. We first take $c=1$. Then
$R_c=\varepsilon\otimes\varepsilon$, so the form is precisely $R^J$.

\begin{question}[Case $c=1$ of {\cite[Question~7.2]{EG1}}]\label{q:torus}
If a reductive affine algebraic group $G$ over $\mathbb C$ admits a minimal Hopf
$2$-cocycle, must $G^\circ$ be a torus? \qed
\end{question}

The classical analogue has an affirmative answer by a theorem of
Drinfeld \cite[Theorem~6.6]{EG1}. A reductive Lie algebra spanned
by the components of a skew solution of the classical Yang--Baxter
equation is abelian. For an
arbitrary Hopf $2$-cocycle there is no given deformation parameter from
which to extract a classical $r$-matrix. Our main result answers
Question~\ref{q:torus} without a deformation hypothesis.

\begin{maintheorem}[Theorem~\ref{thm:reductive-torus} and
Corollary~\ref{cor:parity}]
Let $G$ be a reductive affine algebraic group over $\mathbb C$.
If $\Os(G)$ admits a minimal Hopf $2$-cocycle, then $G^\circ$ is a
torus. More generally, the same conclusion holds if $G$ is the
underlying algebraic group of a minimal pseudoinvolutive cotriangular
Hopf algebra.
\end{maintheorem}

For infinite $G$, the functional $J$ is specified by infinitely many
coefficients. It is not clear that they can all be reduced modulo
the same prime. In Section~\ref{sec:spread} we work with the tensor
structure that $J$ defines on the forgetful
functor $\Rep(G)\to \Vect_{\mathbb C}$. We prove that finitely many morphisms generate the
intertwiners between all mixed tensor powers of a suitable faithful
representation of $G$, uniformly in sufficiently large characteristics.
This allows us to specialize the functor while preserving linear
independence of a prescribed finite family of slices of the form.
We then use successive Frobenius twists to prove that the support
of the specialized functor is a finite group scheme.

In Section~\ref{sec:torus-question} we apply this result to the
direct sum of the trivial representation, the adjoint representation
and its tensor square, tensored with the regular representation of
$K:=G/G^\circ$. The last factor lets us test the action of $G^\circ$
even when the components of $G$ permute its simple Lie ideals.
If $G^\circ$ is not a torus, the quadratic Casimir first shows that
the Lie algebra of the finite subgroup scheme is central in
$\Lie(G^\circ)$. We then use the Howlett--Isaacs theorem to obtain
a solvable finite group acting irreducibly on each simple Lie ideal.
Its action on the tensor square contradicts the connectedness of $G^\circ$.

The paper \cite{G3} classified Hopf $2$-cocycles up to gauge equivalence
when $G^\circ$ is a torus, including the case of a nonsplit extension.
Theorem~\ref{thm:reductive-torus} shows that this classification
exhausts the possibilities for \emph{minimal} Hopf $2$-cocycles on
complex reductive groups. Here minimality is essential. For
instance, $\operatorname{SL}_3(\mathbb C)$ has Hopf $2$-cocycles
supported on a two-dimensional unipotent subgroup
(Remark~\ref{rem:nonreductive-support}).

Suppose that $T:=G^\circ$ is a torus and let $K=G/T$. In the parametrization of \cite{G3},
a fiber functor gives rise to two transitive actions
on a finite set $\widehat T/S$. The character lattice $\widehat T$
acts by translation, and a subgroup $L\subseteq K$ acts by affine
transformations. The stabilizers of the coset $S$ for these actions
are $S$ and $L_S$, respectively. Each carries a $2$-cocycle. The
twisted group algebra of $L_S$ must be simple for the associated
module category to have rank one. The radical of the alternating
form on $S$ determines the intersection of the support with $T$.
Thus among the parameters for fiber functors one obtains the minimal
Hopf $2$-cocycles by requiring $L=K$ and nondegeneracy of the form
on $S$ (Corollary~\ref{cor:reductive-classification}).

Sections~\ref{sec:equivariant-descent}--\ref{sec:commutative-direct-products}
review the results of \cite{G3} used in this description.
We recall how the extension enters the module category data and how
the two stabilizers arise. In Section~\ref{sec:support-calculation}
we also prove that, in a regular family through the trivial Hopf $2$-cocycle
over a connected affine variety, the support of every fiber lies
in $G^\circ$. We conclude by identifying the two stabilizers in
terms of the K\"unneth components for a commutative direct product.

\medskip
\noindent\textbf{Acknowledgements.}
This work was supported by Simons Foundation Award 963288.
The bulk of the argument is due to ChatGPT 6.3 Astra. Namely, ChatGPT was used for proofs in
Sections~\ref{sec:spread} and~\ref{sec:torus-question} and for 
preparation of the manuscript.

\section{Preliminaries}\label{sec:preliminaries}

We work over $\mathbb C$, except in the reduction to positive
characteristic. By a reductive algebraic group we mean an affine
algebraic group whose identity component is reductive. All
representations are rational and finite dimensional unless otherwise
specified. We use the conventions of \cite{A,EGNO,M,S} for Hopf
algebras, tensor categories and algebraic groups.

\subsection{\texorpdfstring{Hopf $2$-cocycles}{Hopf 2-cocycles}}\label{sec:hopf-cocycles}

Let $A$ be a Hopf algebra over a field $k$. We write
$\Delta(a)=a_1\otimes a_2$, suppressing summation, and denote convolution
by $*$. A \textbf{Hopf $2$-cocycle} on $A$ is a convolution-invertible
linear map $J:A\otimes A\to k$ satisfying
\[
 J(a_1b_1,c)J(a_2,b_2)=J(a,b_1c_1)J(b_2,c_2),\qquad
 J(a,1)=J(1,a)=\varepsilon(a)
\]
for every $a,b,c\in A$. The Hopf algebra $A^J$ has the same coalgebra as $A$ and multiplication
\[
 a\cdot_J b=J^{-1}(a_1,b_1)a_2b_2J(a_3,b_3)\qquad (a,b\in A).
\]
We also use the one-sided twisted algebra $A_J$ with product
$a_1b_1J(a_2,b_2)$ for $a,b\in A$.

By a \textbf{fiber functor} we mean an exact faithful $k$-linear
tensor functor to $\Vect_k$. We specify separately when it preserves
the symmetry. A fiber functor on $\Corep(A)$, the category of finite-dimensional
right $A$-comodules, is \textbf{classical} if its underlying linear
functor is isomorphic to the forgetful functor $F:\Corep(A)\to \Vect_k$. With the unit
constraint fixed to be the identity, tensor structures on $F$ correspond
to normalized Hopf $2$-cocycles on $A$. With the notation
$x\mapsto x_{(0)}\otimes x_{(1)}$ for the coaction, our convention is
\begin{equation}\label{eq:tensor-constraint}
 F_{X,Y}:F(X)\otimes F(Y)\longrightarrow F(X\otimes Y),\qquad
 x\otimes y\longmapsto
 x_{(0)}\otimes y_{(0)}J(x_{(1)},y_{(1)}).
\end{equation}
Thus the constraint in the reverse direction acts by $J^{-1}$.

For a convolution-invertible $a\in A^*$ with $a(1)=1$, let
\[
 J^a(h,l):=a(h_1l_1)J(h_2,l_2)a^{-1}(h_3)a^{-1}(l_3)\qquad (h,l\in A).
\]
Two Hopf $2$-cocycles related in this way are \textbf{gauge equivalent}.
Gauge classes correspond precisely to tensor structures on $F$ up to
monoidal natural isomorphism.

\subsection{Cotriangular structures and support}\label{sec:cotriangular}

A \textbf{cotriangular form} $R$ on $A$ is a convolution-invertible
bilinear form with $R^{-1}=R_{21}$ satisfying
\begin{gather*}
 R(ab,c)=R(a,c_1)R(b,c_2),\qquad
 R(a,bc)=R(a_1,c)R(a_2,b),\\
 R(a_1,b_1)a_2b_2=b_1a_1R(a_2,b_2)
\end{gather*}
for every $a,b,c\in A$. Our convention for the resulting symmetry on right comodules is
\[
 x\otimes y\longmapsto y_{(0)}\otimes x_{(0)}R(x_{(1)},y_{(1)}).
\]
The pair $(A,R)$ is \textbf{minimal} if $R$ is nondegenerate.
The twisted form on $A^J$ is $R^J:=J_{21}^{-1}*R*J$.

For $A=\Os(G)$ we take the initial form to be
$\varepsilon\otimes\varepsilon$ unless otherwise specified.
Let $a\in\Os(G)^*$ be any convolution-invertible functional with
$a(1)=1$. For all $f,g\in\Os(G)$ we have
\begin{equation}\label{eq:gaugeR}
 R^{J^a}(f,g)=R^J(T_af,T_ag),\qquad
 T_af:=a(f_1)f_2a^{-1}(f_3).
\end{equation}
Indeed, $R^{J^a}=(a\otimes a)*R^J*(a^{-1}\otimes a^{-1})$ by
commutativity of $\Os(G)$. We have $T_a^{-1}=T_{a^{-1}}$ and
$\varepsilon T_a=\varepsilon$. Both $T_a$ and its inverse preserve
every subcoalgebra. In particular, minimality is invariant under gauge
equivalence.

For an affine algebraic group $G$ over $\mathbb C$, let $H$ be the support of
$J$ and let $p_H:\Os(G)\twoheadrightarrow\Os(H)$ be restriction.
By \cite[Theorem~3.1]{G1} we can choose a gauge in which
$J=I\circ(p_H\otimes p_H)$ for a minimal Hopf $2$-cocycle $I$ on $\Os(H)$.
In this gauge the radical of $R^J$ is exactly $\ker p_H$, since
$R^J$ is the pullback of the nondegenerate form $R^I$. In particular,
$J$ is minimal precisely when $H=G$.

\subsection{Matrix coefficients}\label{sec:coefficients}

Let $B$ be an affine group scheme over $k$, and let $X\in\Rep(B)$
have coaction $\delta_X:X\to X\otimes\Os(B)$. Its {\em coefficient coalgebra}
\[
C_B(X):={\rm span}_k\left\{(\ell\otimes\id)\delta_X(x)\mid
\ell\in X^*,\,\,x\in X\right\}\subseteq \Os(B)
\]
is a finite-dimensional
subcoalgebra of $\Os(B)$. The action of $\Os(B)^*$ factors as
\[
 \Os(B)^*\twoheadrightarrow C_B(X)^*\hookrightarrow\End(X),
 \qquad a\longmapsto(\id\otimes a)\delta_X .
\]
The first map is restriction, and the second is injective by the
definition of $C_B(X)$.
In particular, if $H\subseteq B$ is a closed subgroup scheme and
$C_B(X)\to C_H(X)$ is {\em injective}, the two actions have the same image
in $\End(X)$. Thus every $H$-submodule of $X$ is a $B$-submodule and we have
$\End_H(X)=\End_B(X)$.

Let $F:\Rep(B)\to\Vect_k$ be a fiber functor. For the symmetry $c$ on
$\Rep(B)$ and the ordinary flip $\tau$, write
\[
 c^F_{X,Y}:=F_{Y,X}^{-1}F(c_{X,Y})F_{X,Y},\qquad
 R^F_{X,Y}:=\tau_{F(Y),F(X)}c^F_{X,Y}.
\]
We regard $R^F_{X,Y}$ as an element of
$\End(F(X))\otimes\End(F(Y))$ and set
\[
L_F(X):={\rm span}_k\left\{(\id\otimes\ell)R^F_{X,Y}\mid
 Y\in\Rep(B),\,\, \ell\in\End(F(Y))^*\right\}\subseteq \End(F(X)).
\]
For a classical fiber functor $F:\Rep(B)\to \Vect_k$ with Hopf $2$-cocycle $J$, the entries of
$R^F_{X,Y}$ are the values of $R^J$ on the matrix coefficients of $X$
and $Y$. If $J$ is minimal, then
\begin{equation}\label{eq:slices}
 \dim L_F(X)=\dim C_B(X).
\end{equation}
Indeed, the functionals $R^J(-,b)$, $b\in\Os(B)$, separate the points
of $C_B(X)$ and hence span its dual upon restriction. All $b$ are linear
combinations of matrix coefficients. Since $C_B(X)$ is finite
dimensional, finitely many $Y$ suffice in \eqref{eq:slices}.

\section{Reduction to finite group schemes}\label{sec:spread}

Let $G$ be a reductive algebraic group over $\mathbb C$. Let $K:=G/G^\circ$
be its finite group of connected components and
$\pi:G\twoheadrightarrow K$ the quotient homomorphism sending each
element to its component.
In positive characteristic all subgroups and intersections are
understood scheme-theoretically.

Let $X\in\Rep(G)$. By a \textbf{model} of $(G,X)$ over a finitely
generated $\mathbb Z$-subalgebra $R\subseteq\mathbb C$ we mean a flat
affine group scheme $G_R$ of finite presentation over $R$ and a finite
free $R$-module $X_R$ with an action of $G_R$, together with
identifications
\[
 G_R\times_{\operatorname{Spec}R}\operatorname{Spec}\mathbb C
       \cong G,\qquad X_R\otimes_R\mathbb C\cong X
\]
compatible with the actions. For a homomorphism $R\to k$ to a field,
we write
\[
 G_k:=G_R\times_{\operatorname{Spec}R}\operatorname{Spec}k,
 \qquad X_k:=X_R\otimes_R k.
\]
For instance, tensoring the coaction
$X_R\to X_R\otimes_R\Os(G_R)$ with $k$ gives the coaction on $X_k$.

We may enlarge $R$ to include the coefficients of finitely many
additional data and invert finitely many nonzero elements. Inverting
$a$ restricts the specializations to those in which $a$ remains nonzero.
We first choose a split model of $G^\circ$ over $\mathbb Z$.
Lemma~\ref{lem:component-diagrams} gives a ring $R$ over which the
other components and the representations are defined. In
Proposition~\ref{prop:specialize} we enlarge $R$ to $R_0$ to include
finitely many matrices of the fiber functor. We specialize via a
finite residue field of $R_0$ and then extend scalars to an
algebraically closed field.

\begin{proposition}\label{prop:reduction}
Suppose that $\Os(G)$ admits a minimal Hopf $2$-cocycle $J$, and let $X\in\Rep(G)$. After choosing a model of $(G,X)$, there are
specializations to algebraically closed fields $k$ of arbitrarily
large characteristic with the following properties. There is a finite
subgroup scheme $H\subseteq G_k$ such that $\Os(H)$ admits a minimal
Hopf $2$-cocycle and
\begin{equation}\label{eq:goal}
 C_{G_k}(X_k)\longrightarrow C_H(X_k)
 \quad\text{is injective}.
\end{equation}
One may first enlarge the ring of definition to model finitely many
additional morphisms and impose finitely many open conditions that
hold on the complex fiber.
\end{proposition}

The proof occupies this section. We first give a uniform description
of the morphisms on which the fiber functor will be specialized. We
then extend the specialization to all representations and prove that
its minimal cotriangular quotient comes from a finite group scheme.

\subsection{Mixed tensors and change of characteristic}\label{subsec:diagrams}

Let $F:\Rep(G)\to\Vect_{\mathbb C}$ be the classical fiber functor
given by $J$, and let $d:=\dim C_G(X)$. By the definition of $L_F(X)$
and \eqref{eq:slices}, we can choose $Y_1,\ldots,Y_d\in\Rep(G)$ and
$\xi_i\in\End(F(Y_i))^*$ such that
\[
 (\id\otimes\xi_i)R^F_{X,Y_i},\qquad 1\leq i\leq d,
\]
form a basis of $L_F(X)$
(the $Y_i$ need not be distinct). In the proof of
Proposition~\ref{prop:specialize} we will preserve this independence
by keeping a single $d\times d$ minor nonzero when $d>0$.

Choose a finite-dimensional $G$-module $V_0$ whose matrix
coefficients generate $\Os(G)$ as an algebra. Indeed, each of a
finite set of algebra generators belongs to a finite-dimensional
subcoalgebra by the fundamental theorem of coalgebras. We can take
$V_0$ to be the sum of these subcoalgebras and $\mathbb C1$, with coaction $\Delta$,
since $f=(\varepsilon\otimes\id)\Delta(f)$ for $f\in V_0$.
Let
\begin{equation}\label{faithV}
 V:=V_0\oplus X\oplus\bigoplus_{i=1}^d Y_i\oplus\Os(K),
\end{equation}
where $G$ acts on the regular representation $\Os(K)$ via $\pi$.
The image of $\Os(\GL(V))\to\Os(G)$ contains the coefficients of
$V_0$. Thus $G\to\GL(V)$ is a closed immersion, and $V$ remains
faithful upon adjoining further direct summands.

Choose a {\em maximal torus} $T_0$ of $G^\circ$ and a system of positive
roots. By a \textbf{split model} of $G^\circ$ over $\mathbb Z$ we mean
a smooth affine group scheme $G^\circ_{\mathbb Z}$ with connected
reductive geometric fibers, equipped with a maximal torus
$T_{0,\mathbb Z}$ isomorphic over $\mathbb Z$ to a product of copies
of $\Gm$, and an identification of the complex fiber of this pair
with $(G^\circ,T_0)$. Such a model exists by the classification of
split reductive groups by
root data \cite[Theorems~6.1.16(2) and~6.1.17]{Conrad}. We use the
same character lattice, roots and coroots in every fiber.

Let $X^*(T_0)$ and $X_*(T_0)$ be the character and cocharacter
lattices. Write $\sigma$ for the cone generated by the simple coroots
in $X_*(T_0)\otimes_{\mathbb Z}\mathbb R$. The monoid of dominant
weights consists of the lattice points in the dual cone,
\[
 X^*(T_0)^+=\sigma^\vee\cap X^*(T_0)
 =\{\lambda\in X^*(T_0)\mid
       \langle\lambda,\alpha^\vee\rangle\geq0
       \text{ for every simple root }\alpha\}.
\]
Since $\sigma$ is rational polyhedral, Gordan's lemma
\cite[Proposition~1.2.17]{CLS} gives a finite generating set
$\Lambda_0$ for $X^*(T_0)^+$. This applies also when the dominant
cone contains a linear subspace, as happens when $G^\circ$ has a
positive-dimensional center.

For each $\lambda\in\Lambda_0$, adjoin
$\Ind_{G^\circ}^G\Delta_{G^\circ}(\lambda)$ to $V$ from \eqref{faithV} as a direct
summand, where $\Delta_{G^\circ}(\lambda)$ is the {\em Weyl module of
highest weight $\lambda$}. We continue to denote the enlarged module
by $V$. Since $G/G^\circ$ is finite, the induced module is finite
dimensional. On restriction to $G^\circ$ it is a direct sum of the
subspaces of functions supported on the individual components of
$G$. Evaluation at $1$ identifies the summand supported on $G^\circ$
with $\Delta_{G^\circ}(\lambda)$. Thus all the chosen Weyl modules
occur in $V|_{G^\circ}$ even if they do not extend individually to $G$.

We recall the facts about filtrations and tilting modules used below
\cite[II.4 and Appendix~E to Part~II]{Jan}. For a connected reductive group, a module is
\textbf{tilting} if it has both a {\em Weyl filtration} and a {\em good filtration}
(that is, a filtration by induced modules). Tilting modules are closed
under tensor products, duals and direct summands. If $P$ has a Weyl
filtration and $Q$ has a good filtration, then
$\Ext^i(P,Q)=0$ for~$i>0$. For each dominant weight $\lambda\in X^*(T_0)^+$ there is
a unique indecomposable tilting module of highest weight $\lambda$,
and its highest weight space is $1$-dimensional.

We now choose an {\em integral model} for $V|_{G^\circ}$. In characteristic $0$ this restriction is completely
reducible and every simple module is a Weyl module. We can therefore
choose a decomposition
\[
 V|_{G^\circ}\cong\bigoplus_{j=1}^s\Delta_{G^\circ}(\mu_j)
\]
by decomposing each specified summand separately. In particular,
we retain the copy of $\Delta_{G^\circ}(\lambda)$ supported on
$G^\circ$ in each induced module. For a dominant weight $\mu$, let
$\Delta_{\mathbb Z}(\mu)$ and $\nabla_{\mathbb Z}(\mu)$ be the
integral Weyl and induced modules for $G^\circ_{\mathbb Z}$. These
are finite free over $\mathbb Z$. Their base changes to a field $k$
are the Weyl and induced modules of highest weight $\mu$ for
$G^\circ_k$, denoted by $\Delta_k(\mu)$ and $\nabla_k(\mu)$,
respectively \cite[Part~II]{Jan}. Thus
\[
 V_{\mathbb Z}:=\bigoplus_{j=1}^s\Delta_{\mathbb Z}(\mu_j)
\]
has complex fiber $V|_{G^\circ}$. The action of the other components
will be defined over a larger ring in Lemma~\ref{lem:component-diagrams}.

\begin{claim}\label{claim:integral}
After inverting finitely many primes we have the following properties.
\begin{enumerate}
\item
For some integer $a>0$, the representation over
$S:=\mathbb Z[1/a]$ gives a closed immersion
$G^\circ_S\hookrightarrow\GL(V_S)$.
\item
After enlarging $a$, each $\Delta_k(\mu_j)$ is simple and tilting
over every field $k$ receiving a map from $S$.
\end{enumerate}
\end{claim}

\begin{proof}
(1) The comorphism
\[
 \Os(\GL(V_{\mathbb Z}))\longrightarrow\Os(G^\circ_{\mathbb Z})
\]
is surjective after tensoring with $\mathbb C$, since the restriction
of the closed immersion $G\hookrightarrow\GL(V)$ to $G^\circ$ is a
closed immersion. It is therefore surjective over $\mathbb Q$ by
faithful flatness. For each of finitely many algebra generators of
$\Os(G^\circ_{\mathbb Z})$, choose a preimage over $\mathbb Q$.
Inverting a common denominator gives the desired surjectivity over
$S$, since $\Os(G^\circ_{\mathbb Z})$ is torsion-free.

(2) Over $\mathbb Q$
there is a module isomorphism $\Delta_{\mathbb Q}(\mu_j)\cong\nabla_{\mathbb Q}(\mu_j)$. Choose an equivariant isomorphism for each $j$ and
clear denominators to obtain a map of the integral modules with
nonzero determinant. This map is still equivariant, since the
coaction identities hold over $\mathbb Q$ and their targets are
torsion-free over $\mathbb Z$. Inverting the finitely many determinants
gives isomorphisms $\Delta_k(\mu_j)\cong\nabla_k(\mu_j)$ in every remaining
characteristic. The highest weight line generates the Weyl module
and lies in the simple socle of the induced module. Thus the common
module is simple, and it has both filtrations.
\end{proof}

In particular, $V_k$
is tilting as a $G^\circ_k$-module. By the closure properties recalled above,
all tensor products of $V_k$ and $V_k^*$ are tilting over the same
range of characteristics.

By a \textbf{mixed tensor} over $S$ we mean a tensor word in $V_S$
and $V_S^*$, allowing the empty word $S$ and finite direct sums.
Over a field $k$ we use the corresponding words in $V_k$ and $V_k^*$.
For direct sums we include the inclusions and projections among
the structural maps.

\begin{lemma}\label{lem:diagrams}
After one further localization of $S$, the $G^\circ_S$-morphisms between
mixed tensors are generated, under linear combinations, composition
and tensor product, by the structural maps, symmetries, duality maps
and finitely many additional morphisms. These Hom spaces commute
with base change to fields in every remaining characteristic.
\end{lemma}

\begin{proof}
Let $L:=\GL(V_S)$ and let $U$ be the upper unitriangular subgroup
for a chosen basis of $V_S$. We suppress the base ring in the notation
for the groups and their modules when it is clear from the context.
We use the commuting actions on $\Os(L)$ given by
$(u\cdot f)(g)=f(u^{-1}g)$ on the left and $(h\cdot f)(g)=f(gh)$
on the right, for $u\in U$ and $h\in G^\circ$. The algebra
\[
 B:=\Os(L)^{U_{\rm left}}
\]
is flat over $S$ since it is torsion-free. For finite generation
apply \cite[Theorem~30]{FvK} to the left action of
$\operatorname{SL}(V)$. The formation of $B$ commutes with base change to
fields. Indeed, decompose $B$ by the weights of the left diagonal
torus. Each weight space is the space of sections of the corresponding
line bundle on the flag variety. For dominant weights use integral
base change from Kempf vanishing \cite[Proposition~16]{FvK}.
For the other weights the space of sections vanishes over every
field, hence also over $S$ by torsion-freeness. Here $L$ and
$\operatorname{SL}(V)$ have the same flag variety, and the weight
specifies the action of scalar matrices.

The algebra $B^{G^\circ}$ is finitely generated by power reductivity
\cite[Theorems~8 and~12]{FvK}. Apply the first assertion of
\cite[Theorem~10.5]{vdK} with both the algebra and the module equal
to $B$. It gives finite generation of $H^1(G^\circ_S,B)$ as a
$B^{G^\circ}$-module. Flat base change of the rational cohomology
complex to $\mathbb Q$ gives zero in degree one by linear reductivity.
A single nonzero integer therefore annihilates the finitely many
module generators. Invert this integer.

Let $p$ be a prime that is not inverted in $S$. Since $B$ is flat
over $S$, the sequence
\[
 0\longrightarrow B\xrightarrow{p} B\longrightarrow B/pB
 \longrightarrow 0
\]
is exact.
The associated long exact cohomology sequence gives
\[
 0\longrightarrow B^{G^\circ_S}/pB^{G^\circ_S}
 \longrightarrow (B/pB)^{G^\circ_{\mathbb F_p}}
 \longrightarrow H^1(G^\circ_S,B)[p]\longrightarrow0,
\]
where $[p]$ denotes the subgroup killed by $p$. Since $H^1(G^\circ_S,B)=0$
after localization, the reduction map on invariants is an isomorphism. Invariants commute with the field
extension $\mathbb F_p\to k$ since they are the kernel of the difference
between the coaction and the trivial coaction, and tensoring with $k$
preserves kernels. Combining this with base change for $B$ gives
\begin{equation}\label{eq:invariants}
 B^{G^\circ}\otimes_S k=(\Os(L_k)^{U_{\rm left}})^{G^\circ_{\rm right}}
 \quad\text{for every remaining characteristic.}
\end{equation}

Choose homogeneous generators $f_j$ of $B^{G^\circ}$ for the left torus,
of highest weights $\lambda_j$. Over $\mathbb Q$ each $f_j$ is the image
of a highest weight vector $v_j$ in a mixed $L$-tensor $T_j$ under
an $L$-map
\[
 h_j:T_j\longrightarrow \Os(L)^{G^\circ_{\rm right}} .
\]
Indeed, the simple $L$-module of weight $\lambda_j$ occurs as a
summand of a mixed tensor, and the highest weight vector determines
a map from this summand. After inverting finitely many integers, the
maps and vectors are defined over $S$ and still satisfy $h_j(v_j)=f_j$.
By evaluation at the identity, $h_j$ corresponds to a $G^\circ$-invariant
functional $\ell_j:T_j\to S$.

We first prove spanning over algebraically closed fields $k$
receiving a map from $S$. The assertion over arbitrary fields follows
by faithful flatness, since intertwiners commute with field extensions. Let
$D:=\Os(L_k)^{G^\circ_{\rm right}}$. For every word
$w:=(j_1,\ldots,j_m)$ let $T_w:=\bigotimes_i T_{j_i}$ and let
$h_w:T_w\to D$ be the product of the $h_{j_i}$. Include the empty
word. By \eqref{eq:invariants} the images of the vectors
$\bigotimes_i v_{j_i}$ span $D^{U}$ weight by weight. Each weight
space of $D^U$ is finite dimensional, since it is a subspace of the
corresponding induced module in $\Os(L_k)^{U_{\rm left}}$. Thus for any
finite set of dominant weights we can choose a finite direct sum
$P$ of $T_w$ so that $h:P\to D$ induces surjections
\[
 \Hom_L(\Delta_L(\lambda),P)\twoheadrightarrow
 \Hom_L(\Delta_L(\lambda),D)
\]
for all the chosen weights. Here $\Delta_L(\lambda)$ is the Weyl
module. Its universal property identifies the Hom space with the
$U$-fixed vectors of weight $\lambda$. To apply
\cite[Proposition~21]{FvK} to $L$, apply it first to
$\operatorname{SL}(V)$ in the prescribed scalar weight space.
The scalar matrices and $\operatorname{SL}(V)$ generate $L$ over $k$.

All mixed tensors are tilting for $L$, since the natural module
and its dual are tilting. For a mixed tensor $T$ choose the weights
above to include those of the sections in a Weyl filtration of $T$.
Then every $L$-map $T\to D$
lifts to $P$. To see this, in a filtration step with quotient
$\Delta_L(\lambda)$, extend the lift already constructed on the
preceding submodule to the next one. This is possible since $P$ is
tilting and $\Ext^1_L(\Delta_L(\lambda),P)=0$. The discrepancy factors
through $\Delta_L(\lambda)$, so it also lifts. This proves the claim
by induction.

By Frobenius reciprocity $\Hom_{G^\circ}(T,k)=\Hom_L(T,D)$. Evaluating a lift
at the identity writes the given functional as a sum of products of
the $\ell_j$ precomposed with $L$-maps of mixed tensors. Such $L$-maps
are generated by symmetries and duality. Indeed, moving the dual
factors across the Hom sign reduces this to maps between ordinary
tensor powers of $V$. Scalar matrices force their degrees to agree
for a nonzero map. Schur--Weyl duality over infinite fields
\cite[Proposition~15]{Doty} then gives the assertion. Rigidity also reduces general
$G^\circ$-intertwiners to invariant functionals. The same spanning argument
holds over $\mathbb Q$.

Finally, the integral intertwiner lattice in each matrix space is
saturated, since the coaction equations take values in a torsion-free
$S$-module. Its reduction therefore injects into the modular Hom space.
The diagrams in the generators over $S$ reduce to a spanning set of
this space, so the map is onto. The quotient of the lattice by the
$S$-span of these diagrams is a finite $S$-module with zero reduction
at every maximal ideal. It vanishes by Nakayama's lemma. All primes
excluded above were independent of $T$.
\end{proof}

\begin{lemma}\label{lem:component-diagrams}
There is a finitely generated $S$-subalgebra $R\subset\mathbb C$
over which $G$, the quotient homomorphism $\pi:G\twoheadrightarrow K=G/G^\circ$,
the representation $V$ and its specified summands are defined.
More precisely, the model of $\pi$ fits into an exact sequence
\[
 1\longrightarrow G^\circ_R\longrightarrow G_R
 \xrightarrow{\pi_R}K_R\longrightarrow 1,
\]
where $K_R:=\coprod_{b\in K}\operatorname{Spec}R$ is the constant group scheme associated with $K$.
The generation and base change assertions of Lemma~\ref{lem:diagrams}
hold for $G_R$ over $R$.
\end{lemma}

\begin{proof}
Choose representatives $g_b$ of the components $b\in K=G/G^\circ$, with
$g_1=1$. As a variety $G$ is a disjoint union of copies $G^\circ g_b$ of
$G^\circ$. The finitely many conjugation maps on $G^\circ$, the elements
$g_b g_c g_{bc}^{-1}\in G^\circ$, the matrices of $g_b$ on $V$ and the
inclusions and projections of the specified summands, including
the identification of the regular summand with $\Os(K)$, can all be
defined over such a ring $R$. On the disjoint union
$G_R=\coprod_{b\in K}G^\circ_R g_b$, the map $\pi_R$ sends the
summand $G^\circ_R g_b$ to the copy of $\operatorname{Spec}R$ indexed
by $b$. The group and representation identities hold over $R$ since they
hold over $\mathbb C$ and the split model of $G^\circ$ is flat. Localize further
to retain the closed immersion and to invert $|K|$.

For mixed tensors $P,Q$, the $G^\circ$-intertwiner space over $R$ is
obtained from the one over $S$ by flat base change, since $R$ is
torsion-free over the principal ideal domain $S$.
For $f\in\Hom_{G^\circ_R}(P,Q)$ and $b\in K$, let
\[
 (b\cdot f)(v)=g_b f(g_b^{-1}v)\qquad (v\in P).
\]
Over any commutative $R$-algebra $A$, replacing $g_b$ by $g_bh$ with
$h\in G^\circ_R(A)$ leaves this expression unchanged by
$G^\circ_R$-equivariance of $f$. By normality of $G^\circ_R$, the
map $b\cdot f$ is again $G^\circ_R$-equivariant. Since $g_b g_c$ and
$g_{bc}$ differ by an element of $G^\circ_R(R)$, this defines an
action of $K$ even if the extension does not split. Its fixed points are the $G_R$-maps. Since $|K|$ is
invertible in $R$, the averaging operator
\[
 f\longmapsto \frac{1}{|K|}\sum_{b\in K} b\cdot f\qquad (f\in\Hom_{G^\circ_R}(P,Q))
\]
is an idempotent with image $\Hom_{G_R}(P,Q)$. Over $S$ the
intertwiner module is a submodule of a finite free module over a
principal ideal domain, hence is finite free. Thus
$\Hom_{G^\circ_R}(P,Q)$ is finite free over $R$, and its direct
summand $\Hom_{G_R}(P,Q)$ is finite projective. Since the averaging
idempotent specializes to the averaging idempotent in each fiber,
Lemma~\ref{lem:diagrams} gives the asserted base change for $G_R$.

For a $G^\circ$-map $f:P\to Q$, define a $G$-map
\[
 \widetilde f:P\longrightarrow Q\otimes\Os(K),\qquad
 \widetilde f(v)(b)=(b\cdot f)(v),
\]
where $K$ acts by left translation on functions. Tensor products and compositions
of $G^\circ$-maps give pointwise tensor products and compositions of their
lifts, using the multiplication $m$ of $\Os(K)$ and the symmetries.
For instance, for composable $G^\circ$-maps $f$ and $h$ we have
\[
 \widetilde{hf}=(\id\otimes m)(\widetilde h\otimes\id)\widetilde f.
\]
If $f$ is $G$-linear, then $\widetilde f(v)=f(v)\otimes1$. Applying the invariant
average $\Os(K)\to R$ recovers $f$.

Since $\Os(K)$ is a specified summand of $V$, we may regard each
lift as a map into $Q\otimes V$ by inclusion. Add the projection onto
this summand, its multiplication, unit and average, extended by zero
on complements where necessary. Together with the lifts of the
finitely many generators of Lemma~\ref{lem:diagrams}, these maps
generate all $G$-intertwiners.
\end{proof}

\subsection{Specialization of the fiber functor}\label{subsec:tilting}

We first specialize on mixed tensors and then use tilting modules
to extend the functor to all representations.

\begin{proposition}\label{prop:specialize}
For arbitrarily large primes $p$ there is a dimension-preserving
fiber functor $F_k:\Rep(G_k)\to\Vect_k$ over an uncountable
algebraically closed field $k$ of characteristic $p$ such that the
transported symmetry on $W:=V_k\oplus V_k^*$ is defined over a finite
subfield and
\begin{equation}\label{eq:rank-inequality}
 \dim L_{F_k}(X_k)\geq\dim C_{G_k}(X_k).
\end{equation}
\end{proposition}

\begin{proof}
Use the tensor constraints to identify the value of $F$ on each
tensor word with the corresponding tensor product of vector spaces.
Adjoin to $R$ the entries of the images of the finitely many generators
of Lemma~\ref{lem:component-diagrams}, including the elementary
symmetries, evaluations and coevaluations for $V$ and $V^*$. Denote
the resulting subring of $\mathbb C$ by $R_0$.

For two mixed tensors $P,Q$ we have
\[
 \Hom_{G_R}(P,Q)\otimes_R R_0
 \ \cong\ \Hom_{G_{R_0}}(P_{R_0},Q_{R_0}).
\]
Indeed, $R$ and $R_0$ are both flat over $S$, and the averaging
idempotent on the $G^\circ$-intertwiners commutes with base change.
This argument requires no flatness of $R_0$ over $R$. Writing a map
as a linear combination of diagrams now defines its image over
$R_0$. Two expressions give equal matrices since they do so over
$\mathbb C$. We thus have $R_0$-linear maps on the Hom modules
respecting composition and tensor products. We can tensor these
maps with any residue field, since the Hom modules themselves
commute with specialization by Lemma~\ref{lem:component-diagrams}.

After localizing $R_0$, choose bases for the images under $F$ of
the specified $G$-summands of $V$. Adjoin the coordinates of the
$\xi_i$ chosen in Subsection~\ref{subsec:diagrams} to $R_0$. In a
fixed basis of $\End(F(X))$, the $d$ columns representing
$(\id\otimes\xi_i)R^F_{X,Y_i}$ have rank $d=\dim C_G(X)$.
For $d>0$, invert one nonzero $d\times d$ minor. Thus the specialized
operators remain linearly independent.

To see that $\dim C_G(X)$ is also preserved, let $U^-$ and $U^+$
be the unipotent radicals of opposite Borel subgroups of
$G^\circ_{R_0}$ containing the split maximal torus $T_0$. Then multiplication
identifies $U^-\times T_0\times U^+$ with the big cell $U^-T_0U^+$. In root subgroup
coordinates its functions are polynomials in the root coordinates
and Laurent polynomials in the torus coordinates. Choose a basis of $X_{R_0}$ and
restrict its matrix coefficients to $(U^-T_0U^+)g_b$ for every
$b\in K$. Form the matrix over $R_0$ whose columns are indexed by
these matrix coefficients and whose rows are indexed by pairs
$(b,m)$, where $m$ is a monomial occurring on the component $b$.
The corresponding entry is the coefficient of $m$ in the restriction
to $(U^-T_0U^+)g_b$. The matrix has rank $d=\dim C_G(X)$ over
$\mathbb C$ since the union of the translated cells is dense in $G$.
Every minor of size $d+1$ vanishes in $R_0$ because it vanishes over $\mathbb C$.
If $d>0$, invert a nonzero $d\times d$ minor. The translated cells
remain dense in their respective components in every fiber, so
$\dim C_{G_k}(X_k)=d$.

The image of $\operatorname{Spec}R_0$ in $\operatorname{Spec}\mathbb Z$
is constructible and contains the generic point since $R_0\subseteq
\mathbb C$. Thus it contains a nonempty open set, even after any
further localization at finitely many nonzero elements. For every
sufficiently large prime $p>2$, choose a maximal ideal $\mathfrak m$
of $R_0$ above $p$. The field $k_0:=R_0/\mathfrak m$ is finite
by Zariski's lemma. Choose an uncountable algebraically closed
field extension $k$ of $k_0$. (We use the
uncountability of $k$ in Lemma~\ref{lem:tannaka} and the finiteness
of $k_0$ in Lemma~\ref{lem:finite}.) By Lemma~\ref{lem:component-diagrams} the specialization
defines a tensor functor on all mixed tensors over $k$. The matrix of $c^{F_k}_{W,W}$ is defined over $k_0$, since the
elementary symmetries are among the maps whose entries we adjoined
to $R_0$.

Let $\mathscr T\subseteq \Rep(G_k)$ be the full subcategory consisting of modules
whose restriction to $G^\circ_k$ is tilting. We claim that $\mathscr T$ is obtained
from mixed tensors by splitting idempotents. Every indecomposable
tilting $G^\circ_k$-module of highest weight $\lambda$ occurs as a summand
of a tensor product of the chosen generating tiltings. Indeed, write
$\lambda$ as a sum of generating weights and use the multiplicity-one
highest weight space of the product. Thus every tilting $G^\circ_k$-module
is a summand of the restriction of a mixed tensor. The copies of
the generating Weyl modules in $V_k|_{G^\circ_k}$ are direct
summands by our choice of the integral decomposition of $V_{\mathbb Z}$.

For a $G_k$-module $P$ we have
\begin{equation}\label{eq:indres}
 \Ind_{G^\circ_k}^{G_k}(P|_{G^\circ_k})\cong P\otimes\Os(K)_k.
\end{equation}
The unit and average split off $P$. Inducing a splitting for
$P|_{G^\circ_k}$ now proves the claim for $P\in\mathscr T$. The converse follows
from the closure properties of tiltings. Thus our functor extends
to $\mathscr T$.

The extension preserves dimensions. Indeed, for a mixed tensor $P$
choose generators $b_1,\ldots,b_m$ of its endomorphism module over $R$.
The two matrices
\[
 \sum_{i=1}^m t_i b_i,\qquad \sum_{i=1}^m t_i F(b_i)
\]
have equal characteristic polynomials over $R_0[t_1,\ldots,t_m]$,
since over $\mathbb C$ the underlying linear functor is isomorphic to the
forgetful functor. By base change this applies to every idempotent
of $P_k$. Its characteristic polynomial determines its rank, even
in characteristic $p$.

We next extend the functor to {\em all} modules. The natural tensor functor
\[
 \Phi:K^b(\mathscr T)\longrightarrow D^b(\Rep(G_k))
\]
is fully faithful. Indeed, for $P,Q\in\mathscr T$ and $i>0$,
$\Ext^i_{G_k}(P,Q)$ is a summand of
\[
 \Ext^i_{G_k}\bigl(P,\Ind_{G^\circ_k}^{G_k}(Q|_{G^\circ_k})\bigr)
 \cong \Ext^i_{G^\circ_k}(P|_{G^\circ_k},Q|_{G^\circ_k})=0
\]
by \eqref{eq:indres} and exactness of induction from a subgroup of
finite index. This gives full faithfulness on complexes by induction
on their lengths.

Tilting modules generate $D^b(\Rep(G^\circ_k))$. Indeed, in a
composition series of the indecomposable tilting module of highest
weight $\lambda$, the simple of highest weight $\lambda$ occurs
once. The submodule below this factor and the quotient above it
have only lower composition factors. By induction in the dominance
order they belong to the triangulated subcategory generated by
tiltings, so the two associated triangles give the simple as well. Induction to $G_k$ takes tiltings into $\mathscr T$ since
the restriction of an induced module is the sum of its conjugates.
Thus by \eqref{eq:indres} every $G_k$-module is a direct summand
of an object in the image.

For completeness, $K^b(\mathscr T)$ is closed under splitting
idempotents. Let a chain map $f$ represent an idempotent in the
homotopy category. For large $n$, the Fitting decomposition into
$\ker(f^n)$ and $\operatorname{im}(f^n)$ is a decomposition of
complexes in $\mathscr T$, since the two terms split in each degree.
Projection onto the second summand is a polynomial $P(f)$, where
$P$ can be chosen with $P(0)=0$ and $P(1)=1$ by the Chinese
remainder theorem. Since the homotopy class $[f]$ is idempotent,
\[
 [P(f)]=P([f])=P(0)(1-[f])+P(1)[f]=[f].
\]
Thus the projection onto $\operatorname{im}(f^n)$ and the inclusion
of this subcomplex split $[f]$ in $K^b(\mathscr T)$.

For $A\in K^b(\mathscr T)$, full faithfulness lifts any idempotent
of $\Phi(A)$ to an idempotent of $A$. Hence the essential image of $\Phi$ contains all
$G_k$-modules. It is closed under shifts and cones, so the truncation
triangles show that $\Phi$ is an equivalence. Equip a quasi-inverse
with the monoidal structure transported along this equivalence.
Composing it with termwise application of the functor on $\mathscr T$
gives a triangulated strong monoidal functor
$D^b(\Rep(G_k))\to D^b(\Vect_k)$.

To prove that this functor is $t$-exact, let $\rho$ be half the sum
of the positive roots and put $\lambda_r=(p^r-1)\rho$. This is a
character since $p$ is odd. The Steinberg module
$\St_r=\nabla_k(\lambda_r)=\Delta_k(\lambda_r)$ is self-dual
\cite[II.3]{Jan}. For any $G_k$-module $M$ the module
$M|_{G^\circ_k}\otimes\St_r$ is tilting for sufficiently large $r$.
Indeed, choose a flag of $M$ for the negative Borel with successive
weights $\nu$. All $\lambda_r+\nu$ are dominant for large $r$.
Tensor the flag with the character $\lambda_r$ and induce to
$G^\circ_k$. Kempf vanishing makes induction exact at each step,
so the tensor identity gives a good filtration with sections
$\nabla_k(\lambda_r+\nu)$. Applying the same argument to $M^*$ gives
a Weyl filtration by duality.

Let $Q_r:=\Ind_{G^\circ_k}^{G_k}\St_r$. Both $Q_r$ and
$M\otimes Q_r\cong\Ind_{G^\circ_k}^{G_k}(M|_{G^\circ_k}\otimes\St_r)$ belong to
$\mathscr T$ for large $r$. The derived image of $M$ tensored with the
nonzero vector space which is the image of $Q_r$ is therefore
concentrated in degree zero. So is the image of $M$. Restriction to
the heart gives an exact tensor functor $F_k$, and
\[
 \dim F_k(M)\dim Q_r=\dim(M\otimes Q_r)
\]
gives dimension preservation. Exactness and positivity of dimensions
imply faithfulness. The chosen minor gives \eqref{eq:rank-inequality}.
\end{proof}

\subsection{Finiteness of the support}\label{sec:support}

Fix a specialization as in Proposition~\ref{prop:specialize}. By
\cite[Theorem~5.4.1]{EGNO} the fiber functor $F_k$ reconstructs a
Hopf algebra $A$ with
$\Rep(G_k)\simeq\Corep(A)$ as tensor categories. The transported
symmetry is given by a cotriangular form $r$ on $A$. The antipode
is bijective by rigidity. Let $I$ be the left radical of $r$. The
identities
\[
 r(Sx,Sy)=r(x,y),\qquad r(y,x)=r^{-1}(x,y)=r(Sx,y)\qquad (x,y\in A)
\]
give $S(I)=I$ and show that the right radical is $I$ as well.
The first multiplicativity identity in Section~\ref{sec:cotriangular}
makes $I$ a two-sided ideal of $A$. For $x\in I$, the second one gives
\[
 r(x_1,z)r(x_2,y)=r(x,yz)=0\qquad (y,z\in A).
\]
Since the
functionals $r(-,y)$ separate points of $A/I$, their tensor products
separate points of $(A/I)^{\otimes 2}$. Thus $\Delta(x)$ maps to zero
in this tensor product. Also $\varepsilon(x)=r(x,1)=0$. It follows that
$I$ is a Hopf ideal of $A$ and that the induced form $\bar r$ on $\overline A:=A/I$ is
nondegenerate.

\begin{lemma}\label{lem:tannaka}
There is a closed subgroup scheme $H\subseteq G_k$ identifying the
symmetric tensor functor
\[
 q:\Rep(G_k)\longrightarrow\mathscr D:=\Corep(\overline A)
\]
with restriction to $H$ under a symmetric equivalence
$\mathscr D\simeq\Rep(H)$. The fiber functor on $\mathscr D$ coming
from $\overline A$ need not be symmetric.
\end{lemma}

\begin{proof}
The functor $q$ is dominant. Indeed, a finite
subcoalgebra of $\overline A$ lies in the image of a finite subcoalgebra
of $A$, by lifting a basis and using the fundamental theorem of
coalgebras. Every finite comodule embeds in a sum of copies of its
coefficient coalgebra.

We recall the Tannakian quotient argument of \cite[Proposition~6.5 and
Remark~6.6]{G2}. In $\operatorname{Ind}(\mathscr D)$ take a maximal proper ideal
in the commutative algebra $q(\Os(G_k))$ with its regular translation
action, and let $B$ be the quotient. Such an ideal exists since the unit
is compact. The regular $B$-module is simple internally. Its endomorphism
ring is a division algebra of at most countable dimension over $k$,
since it is $\Hom(\mathbf 1,B)$ and the underlying space of $q(\Os(G_k))$
is a countable union of finite-dimensional spaces. Here we extend
$q$ to ind-objects by filtered colimits. A transcendental
element $z$ would give an uncountable linearly independent family
$(z-a)^{-1}$, $a\in k$. Thus every element is algebraic over $k$,
and the division algebra equals $k$ since $k$ is algebraically closed.

Use left translations on $\Os(G_k)$ and view elements of
$\Os(G_k)\otimes X$ as $X$-valued functions. The map
$s(g)\mapsto g^{-1}s(g)$ trivializes the diagonal action, with
trivial action on the target fiber $X_{\rm vec}$. Applying $q$ and
extending scalars to $B$ gives a natural tensor-compatible isomorphism
$B\otimes q(X)\cong B\otimes_k X_{\rm vec}$ of $B$-modules. By dominance
and exactness, $B\otimes Y$ is a subquotient of a finite sum of copies
of $B$ for every $Y\in\mathscr D$. Since $B$ is simple, this subquotient
is again a finite sum of copies of $B$.

Put $\omega(Y):=\Hom_B(B,B\otimes Y)$. As $\End_B(B)=k$, evaluation
gives an isomorphism $B\otimes_k\omega(Y)\cong B\otimes Y$.
The short exact sequences obtained by tensoring with $B$ split as
$B$-modules, so $\omega$ is exact. It is faithful since tensoring
with $B$ is faithful. Tensoring the evaluation isomorphisms over the
commutative algebra $B$ gives the symmetric tensor structure on
$\omega$. Its composite with $q$ is the ordinary forgetful functor
on $\Rep(G_k)$. Tannaka duality and dominance give the required
closed immersion \cite[Theorem~2.11 and Proposition~2.21(b)]{DM}.
\end{proof}

\begin{lemma}\label{lem:finite}
The group scheme $H$ in Lemma~\ref{lem:tannaka} is finite.
\end{lemma}

\begin{proof}
Let $W:=V_k\oplus V_k^*$ and let $W_i$ be its $i$th Frobenius
twist, with $W_0=W$. In a fixed basis, the matrix coefficients of
$W_i$ are the $p^i$th powers of those of $W$. These powers again
define a representation since the coproduct respects $p$th powers.
All $F_k(W_i)$ have dimension $n:=\dim W$.

We explain how to construct $W_{i+1}$ from $W_i$ using only the
symmetry and operations preserved by an exact functor. For a
$G_k$-module $M$ let $P:=M^{\otimes p}$. The symmetric group
$\mathfrak S_p$ acts on $P$ by permuting the tensor factors. Consider
the composite of the inclusion of the invariants and the quotient
map to the coinvariants,
\[
 (M^{\otimes p})^{\mathfrak S_p}
 \hookrightarrow M^{\otimes p}
 \longrightarrow (M^{\otimes p})_{\mathfrak S_p},
 \qquad v\longmapsto [v].
\]
Here the superscript and subscript mean, respectively,
\[
 P^{\mathfrak S_p}:=\bigcap_{\sigma\in\mathfrak S_p}
       \ker(\sigma-\id_P),\qquad
 P_{\mathfrak S_p}:=P\Big/\sum_{\sigma\in\mathfrak S_p}(\sigma-\id_P)P .
\]
The composite is $G_k$-linear because the permutation action commutes
with the diagonal action of $G_k$.

For a basis $m_1,\ldots,m_r$ of $M$, the orbit sums of basis tensors
form a basis of the invariants, and the classes of orbit
representatives form a basis of the coinvariants. Each orbit sum
maps to the orbit size times the corresponding class. A basis
tensor involving at least two different $m_j$, with multiplicities
$a_1,\ldots,a_r$, has orbit size
$p!/\prod_j a_j!$, divisible by $p$ since every $a_j<p$. Thus only
the classes $[m_j^{\otimes p}]$ survive. In particular, the map
$m\mapsto[m^{\otimes p}]$ is additive and Frobenius-semilinear.
If the action matrix on $M$ is $(f_{ab})$, its matrix on the image
is $(f_{ab}^p)$. This identifies the image with the Frobenius twist
$M^{(1)}$.

Let $k_0$ be a {\em finite} field of definition of $c^{F_k}_{W,W}$ as in
Proposition~\ref{prop:specialize}. Inductively choose bases of
$F_k(W_i)$ in which both $c^{F_k}_{W_i,W_i}$ and $c^{F_k}_{W_i,W}$
are defined over $k_0$. This holds for $i=0$. For $M=W_i$, use
the tensor constraints to identify $F_k(P)$ with $F_k(M)^{\otimes p}$.
The adjacent transpositions act here by the transported symmetry
$c^{F_k}_{M,M}$. Exactness of $F_k$ allows us to compute the preceding
kernels, quotient and image by linear algebra over $k_0$. Choose a
$k_0$-basis of this image before extending scalars to $k$. The hexagon
axioms give the symmetries of $F_k(P)$ with itself and with $F_k(W)$
over $k_0$. By naturality they induce the required symmetries on the
image $F_k(W_{i+1})$. This proves the induction.

The matrices $R^{F_k}_{W_i,W}$ therefore all have size $n^2\times n^2$
and entries in $k_0$. Two of them coincide. Thus for some $i<j$ the
isomorphism $a:F_k(W_i)\xrightarrow{\cong} F_k(W_j)$ matching the
chosen bases intertwines the two operators $R^{F_k}_{W_i,W}$ and
$R^{F_k}_{W_j,W}$ in the first factor. Equivalently,
\[
 (\id\otimes a)c^{F_k}_{W_i,W}=c^{F_k}_{W_j,W}(a\otimes\id).
\]
The hexagon gives the same identity with $W$ replaced by any tensor
power of $W$.

We claim that every $G_k$-module is a subquotient of a finite direct
sum of such powers. Since $G_k\hookrightarrow\GL(V_k)$ is a closed immersion, the
coefficients of $W=V_k\oplus V_k^*$ generate $\Os(G_k)$. Indeed, the
matrix of the dual representation is the transpose of the inverse
matrix, so its entries generate the inverse determinant as well.
Products of coefficients are coefficients of tensor
products. Thus, for any $M\in\Rep(G_k)$, the finite-dimensional space
$C_{G_k}(M)$ is contained in a sum of finitely many
$C_{G_k}(W^{\otimes r})$ with $r\geq0$. For $T:=W^{\otimes r}$ the
maps $(\ell\otimes\id)\delta_T:T\to C_{G_k}(T)$, with $\ell$ ranging
over a basis of $T^*$, are $G_k$-linear by coassociativity and their
images span $C_{G_k}(T)$. Hence each such coalgebra is a quotient
of a finite direct sum of copies of $T$. Finally, the coaction gives
a $G_k$-linear embedding
\[
 M\hookrightarrow M_{\rm vec}\otimes C_{G_k}(M),
\]
where $G_k$ acts trivially on the first factor and by the regular
action on the second. Thus $M$ embeds in a finite direct sum of
copies of $C_{G_k}(M)$, proving the claim.

By exactness and naturality in the second argument, the identity
passes to finite sums, subobjects and quotients, hence to every
$Y\in\Rep(G_k)$. Write $\delta_i,\delta_j$ for the coactions of
$\overline A$ on $F_k(W_i),F_k(W_j)$, respectively.
After undoing the flip and taking matrix entries in $F_k(Y)$ we get
\[
 (\id\otimes\bar r(-,b))\bigl(\delta_j a-(a\otimes\id)\delta_i\bigr)=0
 \qquad (b\in C_{\overline A}(q(Y))),
\]
where $C_{\overline A}(q(Y))$ denotes the span of the coefficients of
the comodule $q(Y)$. These spaces span $\overline A$ since the
coefficients of the original $A$-comodules span $A$. Nondegeneracy of $\bar r$ therefore
makes $a$ a morphism of $\overline A$-comodules.

By Lemma~\ref{lem:tannaka}, $W_i|_H\cong W_j|_H$ as ordinary
representations. Let $(x_{ab})$ be the matrix of $W|_H$. Each
$x_{ab}^{p^j}$ is therefore a linear combination of the
$x_{cd}^{p^i}$ in $\Os(H)$. Since $W$ contains a faithful
representation and its dual, the entries generate $\Os(H)$.
Successive substitution lowers total degree whenever some exponent
is at least $p^j$. Thus
\[
 \Os(H)=\operatorname{span}_k\left\{
  \prod_{a,b=1}^n x_{ab}^{e_{ab}}\mid 0\le e_{ab}<p^j\right\}.
\]
This proves finiteness of the entire group scheme $H$, including its
infinitesimal part.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
By Lemmas~\ref{lem:tannaka} and~\ref{lem:finite}, the functor $F_k$
factors through restriction to the {\em finite} group scheme $H$.
The fiber functor on $\Rep(H)$ coming from $\overline A$ is
linearly isomorphic to the ordinary forgetful functor
\cite[Proposition~5.12.8]{EGNO}. Indeed, the two functors are
represented by projectives in which the projective cover of each
simple occurs with multiplicity equal to its Frobenius--Perron
dimension. Choose a linear isomorphism respecting the unit.
By \eqref{eq:tensor-constraint} it gives a Hopf $2$-cocycle $I$ on
$\Os(H)$. Reconstruction identifies $(\Os(H)^I,R^I)$ with
$(\overline A,\bar r)$, so $I$ is minimal. In these coordinates
$R^{F_k}_{X_k,Y}$ acts by $I_{21}^{-1}I$ on $X_k|_H\otimes Y|_H$.
All first-factor slices thus lie in the image of $\Os(H)^*$ in
$\End(X_k|_H)$. We obtain
\[
 \dim C_{G_k}(X_k)\le\dim L_{F_k}(X_k)
 \le\dim C_H(X_k)\le\dim C_{G_k}(X_k)
\]
by \eqref{eq:rank-inequality}. Thus the restriction of coefficient spaces
is injective, as required.
\end{proof}

\section{The identity component of a reductive group}
\label{sec:torus-question}
We now use the finite subgroup schemes of Proposition~\ref{prop:reduction}
to prove the main theorem.
\begin{theorem}\label{thm:reductive-torus}
Let $G$ be a reductive affine algebraic group over $\mathbb C$.
If $\Os(G)$ admits a minimal Hopf $2$-cocycle, then $G^\circ$ is a torus.
\end{theorem}

\subsection{The adjoint representation}\label{subsec:adjoint-reduction}

Suppose that $\Os(G)$ admits a minimal Hopf $2$-cocycle and that
$G^\circ$ is not a torus. Let $K:=G/G^\circ$ and
$\mathfrak g:=\Lie(G^\circ)$. We apply Proposition~\ref{prop:reduction} to the $G$-module
\begin{equation}\label{eq:tests}
 X:=\Os(K)\otimes (\mathbf 1\oplus\mathfrak g\oplus(\mathfrak g\otimes\mathfrak g)),
\end{equation}
where $G$ acts on $\mathfrak g$ by conjugation. The tensor square of an
individual simple Lie ideal need not be a $G$-module. The factor
$\Os(K)$ will allow us to pass from $G$ to $G^\circ$.

Write $\mathfrak g=\mathfrak z\oplus\mathfrak s_1\oplus\cdots\oplus\mathfrak s_b$, where $\mathfrak z$
is the center and the $\mathfrak s_i$ are simple ideals, with $b>0$.
We explain how to preserve the properties of this decomposition
under specialization. Put $T_{\rm ab}:=G^\circ/G^\circ_{\rm der}$ and let
$\nu:G^\circ\to T_{\rm ab}$ be the quotient. Its restriction to
$Z(G^\circ)^\circ$ is an isogeny of tori, so $d\nu$ is injective on
$\mathfrak z$. Identify $T_{\rm ab}$ with a split torus and spread out the
homomorphism $\nu$ to this torus. We need only the homomorphism
and the injectivity of its differential on $\mathfrak z$ in the
special fiber.

By smoothness, formation of $\Lie(G^\circ)$ commutes with base change.
Enlarge the ring of definition to include the identification of
the model of $X$ with \eqref{eq:tests} formed from the relative Lie
algebra, as well as a basis of this Lie algebra adapted to the
decomposition. The bracket identities expressing centrality of
$\mathfrak z$ and the ideal property of the $\mathfrak s_i$ persist
in every fiber. Invert nonzero maximal minors preserving the
injectivity of $d\nu$ on $\mathfrak z$ and the surjectivity of each
bracket $\wedge^2\mathfrak s_i\to\mathfrak s_i$. Invert also the
determinants of the Killing forms of the $\mathfrak s_i$.

To preserve simplicity, observe that in characteristic $0$ the
adjoint operators of each $\mathfrak s_i$ generate its full
endomorphism algebra by Burnside's theorem. Choose products of
these operators forming a basis of $\End(\mathfrak s_i)$ and invert
the determinant of their coordinate matrix. In the fiber the
adjoint operators still generate the full endomorphism algebra,
so $\mathfrak s_i$ has no nonzero proper ideal. All these choices
impose only finitely many open conditions. We may therefore take
a specialization of characteristic $p>2$ satisfying them all in
Proposition~\ref{prop:reduction}. In this fiber $G^\circ$ preserves each
$\mathfrak s_i$, since the adjoint action permutes the finitely many
simple ideals of $[\mathfrak g,\mathfrak g]$ and $G^\circ$ is smooth
and connected.

We now work over $k$ and omit base change subscripts. Let $H\subseteq G$
be the finite subgroup scheme given by Proposition~\ref{prop:reduction},
let $H_{G^\circ}:=H\cap G^\circ$, and let $Y:=\mathbf 1\oplus\mathfrak g\oplus(\mathfrak g\otimes\mathfrak g)$. Extension by zero from $G^\circ$ identifies
$C_{G^\circ}(Y)$ with the subspace $\delta_1 C_G(Y)\subseteq C_G(X)$,
where $\delta_1\in\Os(K)$ is the characteristic function of the
identity. Indeed, $\delta_1$ is a coefficient of the regular
representation, and $G^\circ$ is open and closed. Restriction to $H$ of a
function in this subspace is extension by zero from $H_{G^\circ}$. Thus
\eqref{eq:goal} implies that
\begin{equation}\label{eq:restrictN}
 C_{G^\circ}(Y)\longrightarrow C_{H_{G^\circ}}(Y)
 \quad\text{is injective}.
\end{equation}
In particular, every $H_{G^\circ}$-stable subspace of $\mathfrak g$ is $G^\circ$-stable,
and for each $M=\mathfrak s_i$ we have
\begin{equation}\label{eq:end}
 \End_{H_{G^\circ}}(M\otimes M)=\End_{G^\circ}(M\otimes M).
\end{equation}
Here we applied Section~\ref{sec:coefficients} to the $G^\circ$-summands of $Y$.

\subsection{The infinitesimal part of the support}\label{sec:casimir}

Write $k[H]:=\Os(H)^*$ for the group algebra of $H$. All formulas involving points of a group scheme are understood over
arbitrary commutative $k$-algebras. The following
consequence of minimality will be used for both the infinitesimal
and the reduced parts of $H$.

\begin{lemma}\label{lem:matrix}
There are a vector space $E$ and a morphism of schemes
$u:H\to\GL(E)$ with $u(1)=1$ such that
\[
 u(g)u(h)=\alpha(g,h)u(gh),\qquad
 \alpha:H\times H\longrightarrow\mathbb G_m .
\]
The matrix entries of $u$ form a basis of $\Os(H)$. In particular the
map $\theta:k[H]\to\End(E)$ given by applying a functional to the
entries of $u$ is a vector space isomorphism.
\end{lemma}

\begin{proof}
Fix a minimal Hopf $2$-cocycle $I$ on $D:=\Os(H)$ as in
Proposition~\ref{prop:reduction}. Put $A=D_I$, with product
$a\cdot b=a_1b_1 I(a_2,b_2)$. Left translations act on $A$ by
algebra automorphisms. The map
\[
 \Phi:A\otimes A\longrightarrow D\otimes A,\qquad
 a\otimes b\longmapsto a_1\otimes(a_2\cdot b)
\]
is bijective. Indeed, it is the ordinary canonical isomorphism
$a\otimes b\mapsto a_1\otimes a_2b$ precomposed with the invertible
map $a\otimes b\mapsto a_1\otimes b_1 I(a_2,b_2)$.

By \cite[Proposition~6.7]{G2}, minimality implies that $A$ is simple.
Here is a direct verification for our convention. Write $j:D\to A$
for the identity on vector spaces. Since $\Phi$ is left $D$-colinear
in the first factor, $\Phi^{-1}(a\otimes1)=a_1\otimes f(a_2)$ for
some $f:D\to A$. Applying $\Phi$ gives $j*f=\varepsilon\,1_A$.
The convolution algebra $\Hom_k(D,A)$ is finite dimensional, so
$f*j=\varepsilon\,1_A$ as well.

Let $Q$ be a two-sided ideal of $A$. For $x\in Q$ and $b\in D$,
the identity $I_{21}*R^I=I$ gives
\[
 x\cdot b=(b_1\cdot x_1)R^I(x_2,b_2),\qquad
 f(b_1)\cdot x\cdot b_2=x_1R^I(x_2,b)\in Q .
\]
Nondegeneracy implies $\Delta Q\subseteq Q\otimes D$. If $Q\ne0$
then $\varepsilon$ is nonzero on $Q$ by the counit axiom. For
$x\in Q$ with $\varepsilon(x)=1$ we have $1=x_1\cdot f(x_2)\in Q$,
as desired. Hence $A\cong\End(E)$ for a vector space $E$ since $k$
is algebraically closed.

The action on $\End(E)$ gives a homomorphism $H\to\PGL(E)$.
Pulling back $\GL(E)\to\PGL(E)$ along this homomorphism gives a
$\Gm$-torsor on $H$, or equivalently the bundle of frames of a line
bundle. The algebra $\Os(H)$ is a finite product of local Artinian
rings. Over each factor an invertible module is free of rank $1$,
so choosing a generator on each factor trivializes the line bundle.
A section of the torsor gives a lift $u$ as a morphism of schemes.
We may multiply $u$ by a constant scalar to arrange $u(1)=1$.
The product $u(g)u(h)u(gh)^{-1}$ lies in the kernel of
$\GL(E)\to\PGL(E)$ and thus gives the regular scalar multiplier
$\alpha(g,h)$.

Evaluating $\Phi(a\otimes b)$ at $g^{-1}$ in the first variable
gives $(g\cdot a)\cdot b=u(g)a u(g)^{-1}b$, where $g\cdot a$
denotes left translation. Multiplying on the left by $u(g)^{-1}$
therefore gives a surjection $a\otimes b\mapsto(g\mapsto a u(g)^{-1}b)$
onto $D\otimes\End(E)$. Thus the entries of $u^{-1}$ span $D$ and
form a basis by dimension. Inversion on $H$ and multiplication by a
common unit take these entries to those of $u$.
\end{proof}

\begin{lemma}\label{lem:central}
We have $\Lie(H)\subseteq\mathfrak z$. Moreover, $H^\circ$ is diagonalizable
and is central in $H_{G^\circ}$.
\end{lemma}

\begin{proof}
The subgroup $H_{G^\circ}=H\cap G^\circ$ is open in $H$ and contains
the identity. Thus
\[
 \mathfrak h:=\Lie(H)=\Lie(H_{G^\circ}).
\]
Conjugation by $H_{G^\circ}$ preserves $\mathfrak h$, so
\eqref{eq:restrictN} makes it $G^\circ$-stable. Differentiating the
adjoint action shows that $\mathfrak h$ is an ideal of $\mathfrak g$. If it is not
central, then $\mathfrak s:=[\mathfrak h,\mathfrak h]$ is a nonempty direct sum of the
simple ideals of $\mathfrak g$. Indeed, a nonzero projection of $\mathfrak h$
to $\mathfrak s_i$ gives $[\mathfrak s_i,\mathfrak h]=\mathfrak s_i$. The ideal $\mathfrak s$ is
preserved by all of $H$, even if the components permute its simple
summands. Its Killing form is nondegenerate.

Use the lift in Lemma~\ref{lem:matrix}. For $x\in\mathfrak h$ let
$b_x:=\theta(x)$, viewing $x$ as a primitive distribution in $k[H]$.
The map $x\mapsto b_x\bmod k\id_E$ is the differential of
$H\to\PGL(E)$, so it is an $H$-equivariant Lie homomorphism.
For dual bases $x_a,x^a$ of $\mathfrak s$ under the Killing form, define
\[
 \rho(x)=\sum_a[b_{x_a},b_{[x^a,x]}]\qquad (x\in\mathfrak s).
\]
This is an $H$-equivariant linear lift of $b_x\bmod k\id_E$.
Indeed, commutators are independent of the scalar ambiguity of the
lifts, and the Killing tensor is invariant. For the Killing form $\kappa$ we have
\[
 \kappa\left(\sum_a[x_a,[x^a,x]],y\right)
 =\sum_a\kappa(x_a,[y,[x,x^a]])
 =\operatorname{tr}(\operatorname{ad}(y)\operatorname{ad}(x))
 =\kappa(x,y).
\]
Thus $\sum_a[x_a,[x^a,x]]=x$, which proves the lifting assertion. These identities are equivariant over all
base algebras, as needed for the group scheme $H$.

It follows that $C:=\sum_a\rho(x_a)\rho(x^a)$ is fixed under
projective conjugation by $H$. Thus $uC=Cu$ in
$\End(E)\otimes\Os(H)$. Applying distributions to the second factor
shows that $C$ commutes with $\theta(k[H])=\End(E)$, so it is scalar.

For $x,y\in\mathfrak s$, apply $x\otimes y$ entrywise to $u(g)u(h)=\alpha(g,h)u(gh)$.
Since $x$ and $y$ are primitive, the product rule gives
\[
 b_xb_y
 =\theta(xy)+(x\otimes\varepsilon)(\alpha)b_y
  +(\varepsilon\otimes y)(\alpha)b_x
  +(x\otimes y)(\alpha)\id_E .
\]
Here $\theta(xy)$ comes from applying $x\otimes y$ to the pullback
of $u$ under multiplication. The middle terms vanish since
$\alpha(g,1)=\alpha(1,h)=1$ and primitive distributions vanish on constants. Thus
\[
 b_xb_y=\theta(xy)+(x\otimes y)(\alpha)\id_E.
\]
Since $\rho(x)-b_x$ is scalar, we obtain
\[
 \theta^{-1}(C)\equiv\sum_a x_a x^a\pmod{k1+\mathfrak h}.
\]
Let $z:=\sum_a x_a x^a$. Since $\theta(1)=\id_E$ and $C$ is
scalar, $z\in k1+\mathfrak h$. But $\varepsilon(z)=0$, so $z$ would
be primitive. In fact,
\[
 \Delta(z)-z\otimes1-1\otimes z
 =\sum_a(x_a\otimes x^a+x^a\otimes x_a)
 =2\sum_a x_a\otimes x^a\ne0,
\]
since $p>2$ and the inverse Killing tensor is symmetric and nonzero.
This contradiction proves $\mathfrak h\subseteq\mathfrak z$.

Since $H^\circ$ is connected, it lies in $H_{G^\circ}$. The
restriction $\nu:H^\circ\to T_{\rm ab}$ now has injective differential.
Its kernel has just one underlying point and zero tangent space.
Its local coordinate ring is $k$ by Nakayama's lemma. Thus this
restriction is a finite monomorphism, hence a closed immersion.
It follows that $H^\circ$ is diagonalizable. Conjugation by
$H_{G^\circ}$ preserves $H^\circ$ and acts trivially on its image
in the torus $T_{\rm ab}$, so $H^\circ$ is central in $H_{G^\circ}$.
\end{proof}

\subsection{The finite group of points}\label{sec:end}

The projective representation of Lemma~\ref{lem:matrix} also
restricts the possible groups of points of $H\cap G^\circ$.

\begin{lemma}\label{lem:solv}
The finite group $\Gamma_{G^\circ}:=H_{G^\circ}(k)$ is solvable.
\end{lemma}

\begin{proof}
Let $\Gamma:=H(k)$. We also use $\Gamma$ and $\Gamma_{G^\circ}$
for the associated constant group schemes over $k$. Since $k$ is
algebraically closed, the reduced subgroup $H_{\rm red}$ has one
point in each connected component of $H$ and maps isomorphically
onto $H/H^\circ$. This gives a section of $H\to H/H^\circ$.
As $H^\circ$ is central in $H_{G^\circ}$ by Lemma~\ref{lem:central},
\[
 H=H^\circ\rtimes\Gamma,\qquad
 H_{G^\circ}=H^\circ\times\Gamma_{G^\circ}.
\]
Let $A:=\End(E)$ and $B:=\theta(k[H^\circ])\subseteq A$ in the notation of
Lemma~\ref{lem:matrix}. The projective multiplication law implies
that $B$ is a subalgebra, normalized by each $u(g)$, $g\in\Gamma$,
and that, as vector spaces,
\begin{equation}\label{eq:decomp}
 A=\bigoplus_{g\in\Gamma} B u(g).
\end{equation}
Indeed, products of functionals on $H^\circ$ applied to $u(d)u(d')$
are obtained by applying functionals on $H^\circ$ to $u(dd')$, with the
scalar factor absorbed in the functional. Similarly, $u(d)u(g)$
differs from $u(dg)$ by a unit in $\Os(H^\circ)$, so the component $H^\circ g$
gives exactly $Bu(g)$. Normality of $H^\circ$ gives the normalization
assertion.

The commutator of the lifts of elements of $H^\circ$ is a scalar
bicharacter. It is trivial since $H^\circ$ is connected and its Cartier
dual $(H^\circ)^\vee$ is \'etale. Thus $B$ is commutative. Its Jacobson
radical is stable under $\Gamma$ and hence generates a nilpotent
two-sided ideal of $A$ by \eqref{eq:decomp}. Simplicity of $A$
implies that this radical is zero.

Fix a primitive idempotent $e$ of $B$ and let $\Gamma_e$ be its
stabilizer in $\Gamma$. Taking the corner of \eqref{eq:decomp} gives
\[
 eAe=\bigoplus_{g\in\Gamma_e} k e u(g)
    \cong k^\beta[\Gamma_e]\cong\operatorname{Mat}_m(k),
 \qquad m:=\dim(eE),
\]
where $\beta$ is the restriction of the scalar multiplier. Indeed,
$eu(g)e=0$ off the stabilizer, and $eB=ke$.

For any subgroup $P\subseteq\Gamma_e$ put
$c_P(g):=\prod_{t\in P}\beta(g,t)$ for $g\in P$. Multiplying
the cocycle identity over $t\in P$ gives
\[
 \beta(g,h)^{|P|}=c_P(g)c_P(h)c_P(gh)^{-1}\qquad(g,h\in P).
\]
If $P$ is a Sylow $p$-subgroup, raising to $|P|$ is an automorphism
of $k^\times$. Thus $\beta|_P$ is a coboundary. The simple
$m$-dimensional module of the matrix algebra stays projective over
$k[P]$, since the twisted group algebra is free over the twisted
subgroup algebra. As $k[P]$ is local, $|P|$ divides $m$. But
$m^2=|\Gamma_e|$, so $|P|=1$.

Now take $P=\Gamma_e$, put $n=|\Gamma_e|$, and choose
$b(g)\in k^\times$ with $b(g)^n=c_{\Gamma_e}(g)$ and $b(1)=1$.
Rescaling the twisted basis by $b(g)^{-1}$ replaces $\beta$ by the
cohomologous $2$-cocycle
\[
 \beta'(g,h)=\frac{\beta(g,h)b(gh)}{b(g)b(h)},
\]
which takes values in $\mu_n(k)$. Since $p\nmid n$, we can identify
$\mu_n(k)$ with $\mu_n(\mathbb C)$ and regard $\beta'$ as a
complex multiplier.

Conjugation by the twisted basis elements permutes the lines they
span. Each conjugacy class contributes one dimension to the center
if the stabilizer of a representative fixes its line pointwise,
and zero otherwise. For $h\in C_{\Gamma_e}(g)$,
conjugation by the twisted basis element of $h$ acts on the line
of $g$ by $\beta'(h,g)/\beta'(g,h)$. The identification of the
groups of roots of unity preserves whether each such scalar is $1$.
Thus the twisted complex group algebra also has one-dimensional
center. It is semisimple by Maschke's theorem and hence simple.

The multiplier $\beta'$ defines a finite central extension
of $\Gamma_e$ by the indicated roots of unity. The resulting
irreducible representation of the extension has degree $m$. The
center of the extension is the scalar subgroup, since no other twisted
basis element is scalar in the full matrix algebra. Hence the
index of the center is $m^2$, so the extension is of central type.
The Howlett--Isaacs theorem \cite{HI} implies that the extension is
solvable, and so is $\Gamma_e$.

It remains to pass from this stabilizer to $\Gamma_{G^\circ}$. For
$g\in\Gamma_{G^\circ}$, conjugation by $u(g)$ multiplies $u(d)$ by a
character of $H^\circ$ since $g$ centralizes $H^\circ$. These operations commute
on $B$. Thus the image of $\Gamma_{G^\circ}$ in $\Aut(B)$ is abelian, and
its kernel is contained in $\Gamma_e$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reductive-torus}]
Choose a {\em simple ideal} $M:=\mathfrak s_i$ of $\mathfrak g$. Its adjoint action is irreducible
over $G^\circ$, since a $G^\circ$-submodule is an ideal of $M$. By
\eqref{eq:restrictN}, $M$ is irreducible over $H_{G^\circ}$ as well.
By Lemma~\ref{lem:central}, the central diagonalizable group $H^\circ$ acts on $M$ by one character,
since its weight spaces are $H_{G^\circ}$-stable. The bracket
$M\otimes M\to M$ is nonzero and equivariant, so this character is
trivial. Thus the action on $M$ factors through $\Gamma_{G^\circ}$, which is solvable by Lemma~\ref{lem:solv}.

Let $\Lambda$ be the image of $\Gamma_{G^\circ}$ in $\GL(M)$. It acts
irreducibly, is nontrivial since $\dim M>1$, and has no nonidentity
scalar since it preserves the bracket. Let $A_0$ be the last nontrivial
term of its derived series. Then $A_0$ is a nontrivial abelian normal
subgroup. The commuting operators from $A_0$ have a common eigenvector.
The sum of their common eigenspaces is $\Lambda$-stable, hence all of
$M$. Thus
\[
 M=\bigoplus_{\lambda}M_\lambda
\]
is a direct sum of at least two nonzero weight spaces, permuted by
$\Lambda$. This argument applies also when $p$ divides $|\Lambda|$.

Let $P$ be the projection on $M\otimes M$ which is the identity on
$M_\lambda\otimes M_\lambda$ and zero on
$M_\lambda\otimes M_\mu$ for $\lambda\ne\mu$. It commutes with $H_{G^\circ}$,
so by \eqref{eq:end} it commutes with $G^\circ$. It follows that $G^\circ$
preserves the closed set
\[
 \{v\in M\mid P(v\otimes v)=v\otimes v\}
  =\bigcup_\lambda M_\lambda .
\]
The equality follows by comparing the components in
$M_\lambda\otimes M_\mu$. Its irreducible components are the individual
weight spaces. The connected group $G^\circ$ must preserve each of them.
This contradicts irreducibility of its adjoint action on $M$.

Thus the derived Lie algebra of the original complex group $G^\circ$ is
zero. Since $G^\circ_{\rm der}$ is connected and semisimple, it is trivial.
Hence $G^\circ$ is a torus.
\end{proof}

\subsection{The cotriangular formulation}\label{subsec:parity}

Recall that a cotriangular Hopf algebra is \textbf{pseudoinvolutive}
if the trace of the square of the antipode on each finite-dimensional
subcoalgebra equals the dimension of that subcoalgebra.

\begin{corollary}\label{cor:parity}
Let $(A,R)$ be a minimal pseudoinvolutive cotriangular Hopf algebra
over $\mathbb C$ whose underlying group $G$ in \cite[Theorem~3.3]{EG1}
is a reductive affine algebraic group. Then $G^\circ$ is a torus.
\end{corollary}

\begin{proof}
By \cite[Theorem~3.3]{EG1}, we may write
\[
 (A,R)\cong(\Os(G)^J,J_{21}^{-1}*R_c*J),\qquad
 R_c:=\tfrac12(\varepsilon\otimes\varepsilon+
 \varepsilon\otimes c+c\otimes\varepsilon-c\otimes c),
\]
where $c\in Z(G)$, $c^2=1$, is viewed as evaluation at $c$.
Let $H\subseteq G$ be the support of $J$. Since $c$ is central, $R_c$ commutes
under convolution with $a\circ m$ for every gauge transformation $a$.
Thus the form transforms by the same change of variables
as in \eqref{eq:gaugeR}. We may therefore assume that $J$ is inflated
from a minimal Hopf $2$-cocycle on $H$. The entire form factors through
$\Os(H\langle c\rangle)$ in each variable. Nondegeneracy gives
$G=H\langle c\rangle$, so $[G:H]\leq2$ and $H^\circ=G^\circ$.
Thus $H$ is reductive, and Theorem~\ref{thm:reductive-torus} applies to $H$.
\end{proof}

\begin{corollary}[{\cite[Theorem~4.2]{EGinv}}]\label{prop:invariant-minimal}
Let $G$ be an affine algebraic group over $\mathbb C$. If a minimal Hopf
$2$-cocycle on $\Os(G)$ is gauge equivalent to an invariant one, then
$G$ is commutative.
\end{corollary}

\begin{proof}
A Hopf $2$-cocycle is invariant if $m*J=J*m$, where $m$ denotes multiplication
on $\Os(G)$. Its support is a commutative closed normal subgroup of $G$ by
\cite[Theorem~4.2]{EGinv}. Minimality makes this subgroup equal to $G$.
\end{proof}

\begin{remark}\label{rem:nonreductive-support}
Theorem~\ref{thm:reductive-torus} concerns minimal Hopf $2$-cocycles. For
example, the subgroup
$U:=\{I+xE_{12}+yE_{13}\mid x,y\in\mathbb C\}$
of $\operatorname{SL}_3(\mathbb C)$ is a copy of $\mathbb G_a^2$. The commuting primitive distributions
$\partial_x,\partial_y$ at the identity give the Hopf $2$-cocycle
$J:=\exp(\partial_x\otimes\partial_y)$ on $\Os(U)$.
The exponential is finite on each pair of polynomials, and the
cocycle identity follows from primitivity and commutativity. The
form $R^J$ pairs $x^a y^b$ only with $x^b y^a$, with value
$(-1)^b a!b!$. Thus $J$ is minimal, and its inflation to
$\Os(\operatorname{SL}_3)$ has nonreductive support $U$. \qed
\end{remark}

\section{Descent for a torus extension}\label{sec:equivariant-descent}

By Theorem~\ref{thm:reductive-torus}, the remaining groups to consider
are the extensions
\begin{equation}\label{eq:extension}
 1\longrightarrow T\longrightarrow G\xrightarrow{\pi}K
 \longrightarrow 1
\end{equation}
with $T$ a complex torus and $K$ finite. We review the construction
of \cite{G3} for such groups. It applies to all Hopf
$2$-cocycles on $\Os(G)$, so we impose minimality only in
Section~\ref{sec:support-calculation}.

All categories and functors below are $\mathbb C$-linear. We consider
semisimple categories with finite-dimensional morphism spaces and
objects of finite length. The rank is the number of isomorphism
classes of simple objects. We call such a category finite if its
rank is finite.

A tensor functor $F:\Rep(G)\to\Vect_{\mathbb C}$ makes
$\Vect_{\mathbb C}$ a module category by letting $X$ act by tensoring
with $F(X)$. Conversely, if a semisimple module category has just one
simple object $V$ up to isomorphism, the multiplicity space
\[
 F(X):=\Hom(V,X\otimes V)
\]
recovers the functor. Indeed, evaluation identifies $X\otimes V$
with $F(X)\otimes V$, and the module associativity isomorphisms
induce the tensor structure on $F$. Semisimplicity gives exactness,
and rigidity gives faithfulness since the unit is a summand of
$X^*\otimes X$ for every nonzero $X$. Thus the first problem is to
find the module categories of rank one. We will see that in the
case of \eqref{eq:extension} all the resulting fiber functors are
classical in the sense of Section~\ref{sec:hopf-cocycles}.

To describe descent, choose lifts $\sigma(k)\in G$ of $k\in K$,
with $\sigma(1)=1$. Write
\[
 \theta_k(t):=\sigma(k)t\sigma(k)^{-1},\qquad
 \sigma(k)\sigma(\ell)=\eta(k,\ell)\sigma(k\ell),
\]
so $\eta(k,\ell)\in T(\mathbb C)$. Since $T$ is commutative,
$\theta$ is independent of the lifts and defines a left action of
$K$. Associativity gives
\[
 \eta(k,\ell)\eta(k\ell,m)
   =\theta_k(\eta(\ell,m))\eta(k,\ell m).
\]
Changing the lifts changes $\eta$ by a coboundary. Thus the extension
class lies in $H^2(K,T(\mathbb C))$, with $K$ acting by $\theta$.

Write $x^k:=x\circ\theta_{k^{-1}}$ for the induced action on
$\widehat T$. This is a left action, so $(x^\ell)^k=x^{k\ell}$.
On a $T$-module $X=\bigoplus_{x\in\widehat T}X_x$, the operator
$u_k$ representing $\sigma(k)$ must carry $X_x$ to $X_{x^k}$. The
remaining requirement is
\begin{equation}\label{eq:gamma-extension}
 u_ku_\ell v=x^{k\ell}(\eta(k,\ell))\,u_{k\ell}v
 \qquad(v\in X_x).
\end{equation}
Conversely these relations on the invertible operators $u_k$ give
a representation of $G$ by letting $t\sigma(k)$ act as
$\rho_X(t)u_k$, where $\rho_X$ denotes the $T$-action.

This is the tensor equivalence $\Rep(G)\simeq\Rep(T)^K$. In the
terminology of \cite{EGNO}, $A_k$ moves a weight $x$ to $x^k$ and
the isomorphism $\gamma_{k,\ell}:A_kA_\ell\xrightarrow{\cong} A_{k\ell}$ acts
on the summand coming from $X_x$ by the scalar in
\eqref{eq:gamma-extension}. The two ways of multiplying three lifts
give the coherence identity for $\gamma$. In particular the
permutation of the weights alone need not determine the tensor
category. Already on a single orbit, the space of weight $x$ carries
a projective action of $K_x:=\{k\in K\mid x^k=x\}$ with multiplier
$x(\eta(k,\ell))$ for $k,\ell\in K_x$.

\begin{proposition}[{\cite{G3}}]\label{prop:equivariantization-modules}
To specify a finite indecomposable semisimple module category over
$\Rep(G)$, one may choose a subgroup $L\subseteq K$ and a finite
indecomposable semisimple $\Rep(T)$-module category $\M$ with an
$L$-equivariant structure. The category associated with the pair is
$\M^L$, with the action obtained by restriction from $G$ to
$\pi^{-1}(L)$. The choices are taken up to $K$-conjugacy and
equivariant module equivalence.
\end{proposition}

\begin{proof}
We recall the descent argument of \cite{G3}, the analogue of
\cite[Proposition~5.4]{ENO} for the present setting. Put $B=\Os(K)$,
with $G$ acting by left translations. For a finite semisimple
$\Rep(G)$-module category $\mathscr P$ let $\mathscr P_B$ be the
category of left $B$-modules in $\mathscr P$. Since $B$ is separable,
submodules split by averaging a splitting with the separability
idempotent. Every module is a summand of a free one, so the free
modules on the finitely many simples of $\mathscr P$ contain all
simples of $\mathscr P_B$ among their summands.

The tensor category of $B$-modules in $\Rep(G)$ acts on
$\mathscr P_B$ by tensor product over $B$. Taking the fiber at
$1\in K$ identifies this tensor category with $\Rep(T)$, since
a $G$-equivariant vector bundle on $K=G/T$ is determined by this
fiber. Pullback of the module structure by $f(h)\mapsto f(hk^{-1})$
defines the action of $k$ on both module categories. On bundles
the new fiber at $1$ is the old fiber at $k$. Identifying it with
the translate of the fiber at $1$ by $\sigma(k)$ gives $A_k$ with
coherence $\gamma_{k,\ell}$ by \eqref{eq:gamma-extension}.

The equivariantization $(\mathscr P_B)^K$ recovers $\mathscr P$.
Indeed, an equivariant $B$-module is a module over the crossed
product of $B$ by right translations. Multiplication operators and
right translations give all the matrix units, identifying this
algebra in $\Rep(G)$ with $\End_{\mathbb C}(B)$. The equivalence
is therefore the usual Morita equivalence $P\mapsto B\otimes P$,
compatible with the $\Rep(G)$-action.

If $\mathscr P$ is indecomposable, $K$ acts transitively on the
indecomposable $\Rep(T)$-summands of $\mathscr P_B$, since each
orbit would give a module summand after equivariantization. Choose
one summand $\M$ and let $L$ be its stabilizer. An equivariant object
is determined by its component in $\M$ with its $L$-equivariance.
The inverse functor takes the sum of its translates over $K/L$.
This gives $\mathscr P\simeq\M^L$, with action through restriction
to $\pi^{-1}(L)$.

Conversely, in $(\M^L)_B$ the point idempotents of $B$ decompose
the underlying object in $\M$ into components indexed by $K$,
permuted by $L$ by left translation. Each orbit $Lb$ gives one
copy of $\M$ as a category, by taking the component at $b$ and
recovering the others by translation. The summand for $L$ recovers
$\M$ with its module structure and $L$-equivariance by taking the
component at $1$. The other summands are its $K$-translates, hence
are indecomposable as well. Transitivity rules out a decomposition
of $\M^L$ as a module category. Changing the chosen summand
conjugates $L$ and transports the equivariant module structure,
which gives the stated equivalence relation.
\end{proof}

\section{Rank one and the two stabilizers}\label{sec:reductive}

Let $(L,\M)$ be a pair as in
Proposition~\ref{prop:equivariantization-modules}. There are two
actions on the simple objects of $\M$. The characters of $T$ act
by tensor product, and $L$ acts by equivariance. We describe the
cocycles attached to the stabilizers of a single simple object for
these two actions, following \cite{G3}.

Write $\delta_x$ for the one-dimensional representation of $T$ of
weight $x$. Since every $\delta_x$ is invertible, each
$\widehat T$-orbit of simple objects spans a module summand of $\M$.
There is only one such orbit. Choosing a simple object identifies
the set of simples with $Y:=\widehat T/S$, where the stabilizer
$S$ has finite index. Write $M_y$ for the simple labelled by $y\in Y$.
Once we identify
$\delta_x\otimes M_y$ with $M_{xy}$, the associator
\[
 (\delta_x\otimes\delta_z)\otimes M_y
 \longrightarrow \delta_x\otimes(\delta_z\otimes M_y)
\]
is a scalar $\Psi(x,z;y)$. The module pentagon reads
\begin{equation}\label{eq:module-cocycle}
 \Psi(xz,w;y)\Psi(x,z;wy)=\Psi(x,zw;y)\Psi(z,w;y)
 \quad(x,z,w\in\widehat T,\ y\in Y).
\end{equation}
We take all unit constraints to be identities. In particular
$\Psi(s,t;S)$ is an ordinary $2$-cocycle on $S$. Its class and the
sublattice $S$ determine the underlying module category
$\M(S,\Psi)$ up to equivalence \cite{EGNO,G3}. Indeed,
\eqref{eq:module-cocycle} is the cocycle identity for the action
groupoid of $\widehat T$ on $Y$. This transitive groupoid is equivalent
to the one-object groupoid with automorphism group $S$, and rescaling
the chosen identifications changes the cocycle by a coboundary.

We specify the equivariance convention to keep track of the extension
in \eqref{eq:extension}. Let $\M^k$ denote $\M$ with $X$ acting as
$A_{k^{-1}}(X)$. For each $k\in L$ there is a module equivalence
$U_k:\M^k\xrightarrow{\simeq}\M$. Using the same letter for the induced permutation
of $Y$, we have
\begin{equation}\label{eq:U-data}
 U_k(xy)=x^k U_k(y),\qquad U_k U_\ell=U_{k\ell}.
\end{equation}
It follows that $S$ is $L$-stable. The coset $S$ need not be fixed
by the permutations $U_k$. In fact, with $a(k):=U_k(S)$, we have
\begin{equation}\label{eq:affine-orbit-action}
 U_k(y)=y^k a(k),\qquad a(k\ell)=a(k)a(\ell)^k .
\end{equation}
Thus transitivity amounts to $a(L)=Y$.

Two families of isomorphisms complete the \textbf{admissible data}
$\mathcal D=(S,\Psi,L,U,\tau,\mu)$ of \cite{G3}. The first records
the module constraints
\[
 \tau_k(X,M):U_k(A_{k^{-1}}(X)\otimes M)
       \xrightarrow{\ \cong\ }X\otimes U_k(M),
\]
and the second consists of module natural isomorphisms
\[
 \mu_{k,\ell}:U_k(U_\ell)^k\xrightarrow{\ \cong\ }
 U_{k\ell}\Gamma_{k,\ell}.
\]
Here $(U_\ell)^k$ is obtained by twisting source and target by $k$,
and $\Gamma_{k,\ell}:(\M^\ell)^k\xrightarrow{\simeq}\M^{k\ell}$ identifies the two
actions by means of $\gamma_{\ell^{-1},k^{-1}}$. Its underlying
functor is the identity.

For clarity, write $t_k(x,y)$ for the scalar $\tau_k(\delta_x,M_y)$
and $m_{k,\ell}(y)$ for $\mu_{k,\ell}(M_y)$ in the above coordinates.
The module constraint of $\Gamma_{k,\ell}$ on the weight $x$ is
\[
 g_{k,\ell}(x)=x^{(k\ell)^{-1}}\bigl(\eta(\ell^{-1},k^{-1})\bigr).
\]
With the unit constraints normalized, the module functor axiom,
module naturality of $\mu$ and associativity of the $L$-action
respectively read
\begin{align*}
 t_k(xz,y)\Psi(x,z;U_k(y))
 &=\Psi(x^{k^{-1}},z^{k^{-1}};y)
     t_k(x,z^{k^{-1}}y)t_k(z,y),\\
 g_{k,\ell}(x)t_{k\ell}(x,y)m_{k,\ell}(x^{(k\ell)^{-1}}y)
 &=m_{k,\ell}(y)t_k(x,U_\ell(y))t_\ell(x^{k^{-1}},y),\\
 m_{k\ell,n}(y)m_{k,\ell}(U_n(y))
 &=m_{k,\ell n}(y)m_{\ell,n}(y).
\end{align*}
For instance, the second identity compares the two maps from
$U_kU_\ell(\delta_{x^{(k\ell)^{-1}}}\otimes M_y)$ to
$\delta_x\otimes U_{k\ell}(M_y)$. The factor $g_{k,\ell}(x)$
accounts for the extension class. These equations on simples
suffice by additivity. Equivalence of data means equivalence of the
pairs in Proposition~\ref{prop:equivariantization-modules}.

To determine the rank, choose $y\in Y$ and let
\[
 L_y:=\{k\in L\mid U_k(y)=y\},\qquad
 \mu_y(k,\ell):=m_{k,\ell}(y)\quad(k,\ell\in L_y),
\]
where we identify $U_k(M_y)$ with $M_{U_k(y)}$. The last coherence
identity makes $\mu_y$ a $2$-cocycle. An equivariant structure on
$M=\bigoplus_y V_y\otimes M_y$ consists of isomorphisms
$v_k:U_k(M)\xrightarrow{\cong}M$ satisfying
\[
 v_kU_k(v_\ell)=v_{k\ell}\mu_{k,\ell}(M).
\]
For $X\in\Rep(\pi^{-1}(L))$, with $u_k:A_kX\to X$ as in
\eqref{eq:gamma-extension}, the structure on $X\otimes M$ is
\[
 U_k(X\otimes M)
 \xrightarrow{U_k(u_{k^{-1}}^{-1}\otimes\id)}
 U_k(A_{k^{-1}}X\otimes M)
 \xrightarrow{\tau_k(X,M)}X\otimes U_k(M)
 \xrightarrow{\id\otimes v_k}X\otimes M .
\]
Here $u_{k^{-1}}^{-1}$ is the inverse of the operator representing
$\sigma(k^{-1})$. Indeed, putting $w_k=u_{k^{-1}}^{-1}$ gives
\[
 \gamma_{\ell^{-1},k^{-1}}(X)\, A_{\ell^{-1}}(w_k)\,w_\ell=w_{k\ell}
\]
by the equivariance of $X$. This identity and module naturality
of $\mu$ give the equivariance condition on $X\otimes M$.

For $k\in L_y$, the maps $v_k$ on $M$ induce a projective action
of $L_y$ on $V_y$ with multiplier $\mu_y$. Conversely, given such a
representation, tensor it with $M_y$ and sum its translates over
$L/L_y$, using the stabilizer action to identify different choices
of representatives. This inverts passage to the multiplicity space
on each orbit, also on morphisms. Hence we get an equivalence of
abelian categories \cite{G3} (cf.\ \cite[Corollary~2.13]{BN} for
fusion categories)
\[
 \M(S,\Psi)^L\simeq
 \bigoplus_{y\in L\backslash Y}\Rep(L_y,\mu_y),
\]
where one representative is chosen in each orbit. Call $\mathcal D$
\textbf{rank one} if $a(L)=Y$ and $\mathbb C^{\mu_S}[L_S]$ is a
full matrix algebra. These are precisely the conditions for
$\M(S,\Psi)^L$ to have one simple object.

\begin{theorem}[{\cite{G3}}]\label{thm:module-and-fiber-classification}
Admissible data up to equivalence parametrize the finite
indecomposable semisimple module categories over $\Rep(G)$.
The rank-one data parametrize fiber functors up to tensor
isomorphism, and every such functor is classical. \qed
\end{theorem}

The last assertion can be seen by forgetting equivariance. Let $\overline V$ be the image in $\M$ of the unique simple object $V$
of $\M^L$, and write $\ell$ for length in $\M$. Since each character
acts by a permutation of the simple objects, we have
\[
 (\dim X)\ell(\overline V)
 =\ell(X|_T\otimes\overline V)
 =(\dim F(X))\ell(\overline V).
\]
The last equality follows by forgetting equivariance in
$X\otimes V\cong F(X)\otimes V$. Thus
\[
 \dim F(X)=\dim X.
\]
By semisimplicity, choosing vector space isomorphisms on the
simple objects identifies $F$ with the forgetful functor as a
\emph{linear} functor. Transporting the tensor structure along such an
isomorphism gives a Hopf $2$-cocycle $J_{\mathcal D}$ by
\eqref{eq:tensor-constraint}. Changing the isomorphism amounts to
a gauge transformation.

\begin{corollary}[{\cite{G3}}]\label{cor:hopf-cocycle-classification}
The assignment $\mathcal D\mapsto[J_{\mathcal D}]$ identifies
equivalence classes of rank-one admissible data with gauge classes of Hopf
$2$-cocycles on $\Os(G)$. \qed
\end{corollary}

For rank-one data, write
$\mathbb C^{\mu_S}[L_S]\cong\operatorname{Mat}_d(\mathbb C)$.
Since the orbit of $S$ has size $[\widehat T:S]$ and its stabilizer
has order $d^2$, we recover the index formula of \cite{G3},
\begin{equation}\label{eq:bounded-index}
 [\widehat T:S]\,d^2=|L|.
\end{equation}
In particular only finitely many sublattices can occur, since their
indices are bounded by $|K|$. Once $L$ and $S$ are fixed, there are
also only finitely many possibilities for $a$ in
\eqref{eq:affine-orbit-action}. The class on $S$ can still vary in an infinite family,
as happens for $K=1$ and $\dim T\geq2$.

\section{Supports and minimality}\label{sec:support-calculation}

For the support to be all of $G$, it must meet every component
and contain $T$. The subgroup $L$ determines which components it
meets, while the $2$-cocycle on $S$ determines its intersection with $T$. For rank-one admissible data $\mathcal D$ let
\begin{equation}\label{eq:toral-isotropy-cocycle}
 \psi_{\mathcal D}(s,t):=\Psi(s,t;S),\qquad
 R_{\mathcal D}(s,t):=
 \frac{\psi_{\mathcal D}(s,t)}{\psi_{\mathcal D}(t,s)}
 \quad(s,t\in S).
\end{equation}
Write $\Lambda_{\mathcal D}:=\Rad(R_{\mathcal D})$ for the subgroup
of elements of $S$ pairing trivially with all of $S$. For
$D\subseteq\widehat T$ we write $D^\perp:=\bigcap_{x\in D}\ker x$.

\begin{theorem}[{\cite{G3}}]\label{prop:factorization}
The support of $J_{\mathcal D}$ has a representative $H_{\mathcal D}$
in its conjugacy class for which the restriction of $\pi$ gives an
exact sequence
\begin{equation}\label{eq:support-from-admissible-data}
 1\longrightarrow\Lambda_{\mathcal D}^{\perp}
 \longrightarrow H_{\mathcal D}\xrightarrow{\ \pi\ } L
 \longrightarrow 1 .
\end{equation}
\end{theorem}

\begin{proof}
We give the calculation of \cite{G3} with the convention
\eqref{eq:tensor-constraint}. Put $G_L=\pi^{-1}(L)$. The action of
$\Rep(G_L)$ on $\M^L$ gives a classical fiber functor by the length
argument in Section~\ref{sec:reductive}. Choose its cocycle $J_L$ in
a gauge inflated from a minimal cocycle on a subgroup $H\subseteq G_L$.
Restriction from $G$ to $G_L$ gives the original action. Consequently
$H$ represents the support of $J_{\mathcal D}$ in $G$.

Let $\mathcal A$ be the internal endomorphism algebra of the unique
simple object $V$ of $\M^L$, taken in $\Ind(\Rep(G_L))$. We first
compute its center by the argument of \cite[Theorem~3.5]{G1}, keeping
track of the side of the twist. For the fiber functor $F$ on
$\Rep(G_L)$ we have
\[
 \Hom_{G_L}(X,\mathcal A)
 =\Hom_{\M^L}(X\otimes V,V)\cong F(X)^* .
\]
In the chosen linear coordinates, a functional $\ell\in F(X)^*$
corresponds to $x\mapsto[g\mapsto\ell(gx)]$. This realizes
$\mathcal A$ as $\Os(G_L)$ with right translations. Composition
uses the inverse tensor constraint, so its product is
\[
 f\star h=J_L^{-1}(f_1,h_1)f_2h_2.
\]
The center $Z$ is stable under right translations, whence
$\Delta Z\subseteq Z\otimes\Os(G_L)$. Evaluating $z\star f=f\star z$
at $1$ gives $J_L^{-1}(z,f)=(J_L)_{21}^{-1}(z,f)$ for $z\in Z$.
The coideal inclusion lets us convolve this equality on the right
with $J_L$. Thus
\[
 R^{J_L}(z,f)=\varepsilon(z)\varepsilon(f).
\]
By minimality on $H$, the function $z$ is constant on $H$. The
same holds for every right translate of $z$, so $z$ is left
$H$-invariant. Conversely, left $H$-invariant functions multiply
ordinarily on both sides by inflation and normalization. We conclude
that $Z=\Os(H\backslash G_L)$, or by inversion $\Os(G_L/H)$ with
left translations.

We next compute $Z$ as a $T$-module. The restriction of $\mathcal A$
to $T$ is the internal endomorphism algebra of $\overline V$ in $\M$.
Indeed, the latter algebra carries the $L$-equivariance induced by
that of $V$. Under the representing isomorphism, equivariant maps
into this algebra correspond to equivariant maps
$X|_T\otimes\overline V\to\overline V$, compatibly with composition.
This gives the assertion by the universal property of $\mathcal A$.

The degree-$x$ part consists of maps $\delta_x\otimes\overline V\to
\overline V$. Every simple $M_y$ occurs in $\overline V$ with
multiplicity $d$ by transitivity and the stabilizer description.
The corner at one copy of $M_S$ is $\mathbb C^{\psi_{\mathcal D}}[S]$,
since composition there uses the associator $\Psi(s,t;S)$. Choose
a homogeneous isomorphism from this copy to each of the other
copies of simples, using a representative of the corresponding
coset in $\widehat T$. Each such map has a homogeneous inverse
after rescaling the reverse map. These choices identify the algebra
with a matrix algebra of size $d|Y|$ over this corner, with the
row and column degrees shifted by the chosen representatives.
The shifts cancel on the diagonal. The center of the corner is
spanned by the basis elements of degrees in $\Lambda_{\mathcal D}$,
so these are the weights of $Z$, each with multiplicity one.

In particular $\dim Z^T=1$. On $G_L/H$ the $T$-orbits are open
and closed and indexed by $L/\pi(H)$. Their number is $\dim Z^T$,
so $\pi(H)=L$ and $G_L/H\cong T/(H\cap T)$ as a $T$-variety.
The character lattice of this quotient torus is therefore
$\Lambda_{\mathcal D}$. This gives $H\cap T=\Lambda_{\mathcal D}^\perp$
and proves \eqref{eq:support-from-admissible-data}.
\end{proof}

Combining this calculation with the reduction in
Section~\ref{sec:torus-question} gives the classification for
arbitrary reductive groups.

\begin{corollary}\label{cor:reductive-classification}
Let $G$ be a reductive algebraic group over $\mathbb C$.
\begin{enumerate}
\item
If $G^\circ$ is not a torus, $\Os(G)$ admits no minimal Hopf $2$-cocycle.
\item
If $T=G^\circ$ is a torus, the gauge classes of minimal Hopf
$2$-cocycles correspond bijectively to the equivalence classes of
admissible data $(S,\Psi,K,U,\tau,\mu)$ satisfying
\[
 \begin{gathered}
  K\text{ acts transitively on }\widehat T/S\text{ via }U,\\
  \mathbb C^{\mu_S}[K_S]\text{ is simple},\qquad
  \Rad(R_{\mathcal D})=\{1\}.
 \end{gathered}
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Theorem~\ref{thm:reductive-torus} gives the first assertion.
In the toral case Corollary~\ref{cor:hopf-cocycle-classification}
gives all gauge classes. For the support to equal $G$ it must
contain $T$ and map onto $K$. By
Theorem~\ref{prop:factorization} these two requirements are
$\Lambda_{\mathcal D}=\{1\}$ and $L=K$, respectively.
\end{proof}

\subsection{One-dimensional identity component}\label{sec:bounds-examples}

For $T=\Gm$ the sublattice $S$ is cyclic, so its alternating form
is trivial. The kernel in \eqref{eq:support-from-admissible-data}
is then $S^\perp$, of order $[\widehat T:S]$. Together with
\eqref{eq:bounded-index}, this gives the following bound.

\begin{corollary}[{\cite{G3}}]\label{cor:one-dimensional-support}
If $G^\circ=\Gm$, the support $H$ of any Hopf $2$-cocycle on
$\Os(G)$ is finite, with
\[
 |H|=[\widehat T:S]\,|L|=|L|^2/d^2\leq |K|^2 .
\]
In particular no such Hopf $2$-cocycle is minimal on $G$. \qed
\end{corollary}

\begin{example}\label{ex:split-nonsplit}
The two extensions in \cite{G3} with $K$ of order $2$ acting by
inversion illustrate the role of $\eta$. Let $j$ lift the nonidentity
component. Since $(tj)^2=j^2$ for $t\in T$, the element $j^2$ is
independent of the lift. It is fixed by inversion and hence equals
$1$ or $-1$. These are the two classes in $H^2(K,T(\mathbb C))$
for the inversion action. In the first case $G=\Gm\rtimes K$, and
in the second $G$ is the normalizer of the
diagonal torus in $\operatorname{SL}_2(\mathbb C)$.

For a nontrivial gauge class of Hopf $2$-cocycles the only possibility in
\eqref{eq:bounded-index} is $L=K$, $d=1$, $S=2\mathbb Z$.
Thus $H=\langle-1,tj\rangle$ for some $t\in T$. If $j^2=-1$,
this group is cyclic of order $4$ and cannot support a minimal
cocycle. If $j^2=1$, it is a Klein four group. Its character group
admits just one nondegenerate alternating bicharacter, and all the
choices of $H$ are conjugate since $s(tj)s^{-1}=s^2tj$ for $s\in T$.
The finite group classification \cite{Mo} therefore gives two
gauge classes in the split case and only the trivial one in the
nonsplit case. \qed
\end{example}

\subsection{Regular families}\label{subsec:regular-families}

Gelaki \cite{G3} proved that if a regular deformation of the
trivial Hopf $2$-cocycle on a reductive group has a minimal fiber,
then the group is a torus. We give a proof for families over an
arbitrary connected affine variety. By
Theorem~\ref{thm:reductive-torus} it suffices to control the image of
the support in the component group. We do this for every fiber and
for any affine algebraic group.

Let $\Sigma$ be a connected affine variety over $\mathbb C$ and
put $A:=\Os(\Sigma)$.
By a \textbf{regular family} we mean a normalized Hopf $2$-cocycle
$J:\Os(G)^{\otimes 2}\to A$ whose convolution inverse also takes
values in $A$. We denote evaluation at $t\in\Sigma$ by $J(t)$.

\begin{proposition}\label{prop:deformation-connectedness}
Let $G$ be any affine algebraic group over $\mathbb C$. If
$J(t_0)=\varepsilon\otimes\varepsilon$ for some $t_0\in\Sigma$,
then the support of $J(t)$ lies in $G^\circ$ for every $t\in\Sigma$.
\end{proposition}

\begin{proof}
Let $\pi:G\to K=G/G^\circ$ be the quotient and let
$J_K:=J\circ(\pi^*\otimes\pi^*)$. Then $\pi^*$ identifies
$B:=(A\otimes_{\mathbb C}\Os(K))^{J_K}$ with a Hopf subalgebra of
$(A\otimes_{\mathbb C}\Os(G))^J$. Its
augmentation ideal $I$ satisfies $I=I^2$. Indeed, the unit splits
the augmentation, so $I$ is a finite $A$-module and its formation
commutes with base change. By right exactness applied to the
multiplication $I\otimes_A I\to I$, the fiber of $I/I^2$ at a
closed point $t$ is $I_t/I_t^2$. Its dual consists of the primitive
elements of $B_t^*$. A nonzero primitive element in characteristic
zero generates a polynomial algebra, which is impossible in $B_t^*$.
Thus $I/I^2=0$ by Nakayama's lemma.

For a finite-dimensional subcoalgebra $C\subseteq\Os(G)$, consider
the ideal $\mathfrak a_C$ of $A$ generated by the pairings
$R^J(I,C)$, extending $R^J$ by $A$-bilinearity. Since
\[
 R^J(u\cdot_J v,f)=\sum R^J(u,f_1)R^J(v,f_2)
 \qquad(u,v\in I,\ f\in C),
\]
the equality $I=I^2$ implies $\mathfrak a_C=\mathfrak a_C^2$.
A finitely generated idempotent ideal is generated by an idempotent.
As $\Sigma$ is connected and the pairings vanish at $t_0$, this
ideal is zero.

Taking the union over $C$ shows that the radical in every fiber
contains the pullback of the augmentation ideal of $\Os(K)$.
By \eqref{eq:gaugeR} this inclusion survives gauge transformations,
since $T_a$ preserves both the subcoalgebra $\pi^*\Os(K)$ and the counit.
In a gauge inflated from the support $H_t$, the radical consists
of the functions vanishing on $H_t$. Thus all functions on $K$
vanishing at $1$ vanish on $\pi(H_t)$, giving $\pi(H_t)=\{1\}$.
\end{proof}

\begin{corollary}\label{thm:deformation-torus}
If $G$ is reductive and a regular family on $\Os(G)$ contains both
the trivial Hopf $2$-cocycle and a minimal Hopf $2$-cocycle, then $G$ is a torus.
\end{corollary}

\begin{proof}
The minimal fiber has support $G$. Thus $G=G^\circ$ by
Proposition~\ref{prop:deformation-connectedness}, and
Theorem~\ref{thm:reductive-torus} shows that this group is a torus.
\end{proof}

\begin{corollary}\label{cor:regular-classes}
Suppose $T=G^\circ$ is a torus. The gauge classes occurring in
regular families through the trivial Hopf $2$-cocycle are precisely those
with $L=\{1\}$.
\end{corollary}

\begin{proof}
Necessity follows from Proposition~\ref{prop:deformation-connectedness}
and \eqref{eq:support-from-admissible-data}. If $L=\{1\}$, the class
comes by inflation from $T$. In a basis of $\widehat T\cong\mathbb Z^r$,
every alternating bicharacter is the commutator of a $2$-cocycle
\[
 (x,y)\longmapsto\prod_{i<j}q_{ij}^{x_i y_j}.
\]
The commutator determines the class, since $\Ctimes$ is divisible. Letting the $q_{ij}$ vary as
coordinates on $(\Gm)^{\binom r2}$ gives a regular family containing
the trivial member at $(1,\ldots,1)$. Inflation to $G$ gives the
desired family.
\end{proof}

\section{The mixed component for a commutative direct product}
\label{sec:commutative-direct-products}

When $G=T\times K$ with $K$ finite abelian, one can test minimality
directly on the character group. The comparison in \cite{G3}
explains why even a trivial action of $K$ on $\widehat T$ can give
a nontrivial orbit in Section~\ref{sec:reductive}.

Indeed, $\Os(G)$ is the group algebra of $\widehat T\times\widehat K$.
A gauge class is determined by its alternating bicharacter, since
$\Ctimes$ is divisible. Restricting this bicharacter to the two
factors and pairing one factor with the other gives the three
K\"unneth components. Write $[\psi]$ and $[\xi]$ for the
classes on $\widehat T$ and $\widehat K$, respectively. The mixed
component is the homomorphism $\lambda:\widehat T\to K$ determined by
\[
 \beta(\lambda(x))=R^J((x,1),(1,\beta)).
\]
In other words the group of gauge classes is canonically
\[
 H^2(\widehat T,\Ctimes)\times\Hom(\widehat T,K)
 \times H^2(\widehat K,\Ctimes).
\]
A representative of the triple $([\psi],\lambda,[\xi])$ is
\begin{equation}\label{eq:mixed-cocycle}
 J((x,\alpha),(y,\beta))
       =\psi(x,y)\,\beta(\lambda(x))\,\xi(\alpha,\beta).
\end{equation}
Define $r_\xi:\widehat K\to K$ by
$\beta(r_\xi(\alpha))=R^\xi(\alpha,\beta)$, and let
$N=\Imop(r_\xi)=\Rad(R^\xi)^\perp$. Testing against the two factors
separately gives
\begin{equation}\label{eq:R-block}
 (x,\alpha)\in\Rad(R^J)
 \ \Longleftrightarrow\
 \begin{cases}
 R^\psi(x,-)=\alpha\circ\lambda,\\
 \lambda(x)r_\xi(\alpha)=1 .
 \end{cases}
\end{equation}
The group radical is trivial precisely when the corresponding
bilinear form on the group algebra is nondegenerate. Indeed, distinct
characters are linearly independent, whereas a nonidentity radical
element and the identity give the same character.

\begin{corollary}[{\cite{G3}}]\label{cor:kunneth-equivariantization-minimality}
The cocycle in \eqref{eq:mixed-cocycle} is minimal if and only if
\[
 \Rad(R^\psi)=\{1\}\qquad\text{and}\qquad
 \lambda(\widehat T)N=K .
\]
\end{corollary}

\begin{proof}
Let $m=|K|$ and recall that $\widehat T$ is torsion-free.
Every $x\in\Rad(R^\psi)$ gives $(x^m,1)\in\Rad(R^J)$, and
$x^m\ne1$ if $x\ne1$. Conversely, if $(x,\alpha)\in\Rad(R^J)$,
then $x^m\in\Rad(R^\psi)$. Thus when the toral form is nondegenerate
the only possible radical elements are $(1,\alpha)$, where $\alpha$
annihilates both $\lambda(\widehat T)$ and $N$. This proves the
criterion.
\end{proof}

In particular a mixed component can compensate for a degenerate
finite form.

Let $\mathcal D_J$ be rank-one data for $[J]$. We describe the two
stabilizers in the comparison of \cite{G3}, using the convention
of \eqref{eq:tensor-constraint}. In the descent of
Section~\ref{sec:equivariant-descent},
the fiber functor sends $\mathscr O(K)$ to the twisted group algebra
$\mathbb C^\xi[\widehat K]$. Indeed, in the basis
$u_\beta(k)=\beta(k)^{-1}$ the tensor constraint multiplies the
ordinary product by $\xi(\alpha,\beta)$. The basis vectors with
$\beta\in B:=\ker r_\xi$ span the center. Rescale them to trivialize
the symmetric cocycle on $B$. This identifies the center with
$\mathbb C[B]$, so the simple blocks are indexed by $\widehat B=K/N$.
This choice of rescaling fixes an origin for the set of blocks.

We use left modules as in Section~\ref{sec:equivariant-descent}.
Pullback by $f(h)\mapsto f(hk^{-1})$ multiplies the action of
$u_\beta$ by $\beta(k)$ and translates blocks by $kN$. For the
action of $\delta_x$, we move $u_\beta$ past the character $(x,1)$
by the transported symmetry. This multiplies its action by
the scalar
\[
 \frac{J((1,\beta),(x,1))}{J((x,1),(1,\beta))}
 =\beta(\lambda(x))^{-1}.
\]
It follows that the orbit of the base block $N$ and its stabilizers
are described by
\begin{equation}\label{eq:dictionary-S-L}
 L_J=\lambda(\widehat T)N,\qquad S_J=\lambda^{-1}(N),\qquad
 \widehat T/S_J\xrightarrow{\ \sim\ }L_J/N,\quad
 xS_J\longmapsto\lambda(x)^{-1}N .
\end{equation}
Here $L_J$ acts by translation, so the finite stabilizer is $N$.

For the multipliers, let $e$ be the central idempotent of this block
and choose lifts $\alpha_n\in\widehat K$ with $r_\xi(\alpha_n)=n$
and $\alpha_1=1$. Write $b_n=eu_{\alpha_n}$. These elements form
a basis of the block, since the lifts represent the cosets modulo
$B$. Define scalars $\sigma(n,p)$ by $b_nb_p=\sigma(n,p)b_{np}$. Conjugation by $b_n$ acts
on $eu_\beta$ by $\beta(n)$, so $b_n^{-1}$ identifies the translate
of the simple module by $n$ with the original module. The identity
\[
 b_n^{-1}b_p^{-1}=\sigma(p,n)^{-1}b_{np}^{-1}
\]
shows that the intertwiners on the simple block have multiplier
$\sigma(p,n)^{-1}$. The operators on the multiplicity space must
cancel this multiplier, giving $\mu_{S_J}(n,p)=\sigma(p,n)$.
Thus the twisted stabilizer algebra is the opposite of the chosen
matrix block.

For $s\in S_J$, the scalar $\beta(\lambda(s))^{-1}$ instead
gives the intertwiner $b_{\lambda(s)}$ from the translated simple
to the original one. The module associator acts by the inverse
tensor constraint. Composing the intertwiners for $s,t$ and comparing
with the one for $st$ gives the cocycle
$\psi(s,t)^{-1}\sigma(\lambda(s),\lambda(t))$. Taking commutators gives
\begin{equation}\label{eq:explicit-isotropy-form}
 R_{\mathcal D_J}(s,t)
 =R^\psi(s,t)^{-1}
  R^\xi(\alpha_{\lambda(s)},\alpha_{\lambda(t)})
 \qquad(s,t\in S_J).
\end{equation}
Changing a lift by an element of $B$ leaves the pairing unchanged.
The second factor explains why the toral component alone need
not determine the lattice form.

One can check directly that
$\Rad(R_{\mathcal D_J})=\operatorname{pr}_{\widehat T}\Rad(R^J)$,
as in \cite{G3}. For $s\in S_J$ let $\beta_s=\alpha_{\lambda(s)}^{-1}$.
By alternation,
\[
 R^\xi(\alpha_{\lambda(s)},\alpha_{\lambda(t)})
 =\beta_s(\lambda(t))\qquad(t\in S_J).
\]
Thus $s$ is in the radical of \eqref{eq:explicit-isotropy-form}
if and only if $R^\psi(s,-)/(\beta_s\circ\lambda)$ is trivial on
$S_J$. By \eqref{eq:dictionary-S-L} this character then factors
through $\lambda$ modulo $N$, and the resulting character of
$L_J/N$ extends to a character $\chi$ of $K/N$. Viewing $\chi$ as a
character of $K$, we have $\chi\in B$, so $(s,\beta_s\chi)$ satisfies
\eqref{eq:R-block}. Conversely, the second condition of
\eqref{eq:R-block} puts $s$ in $S_J$ and the second coordinate in
$\beta_s B$. The first condition now gives the required triviality
on $S_J$. In particular, this agrees with
Theorem~\ref{prop:factorization}, since the support in the
commutative case is $\Rad(R^J)^\perp$. Indeed, the bicharacter
descends to a nondegenerate one on the quotient of the character
group by its radical, where it is the commutator of a cocycle.
Inflation recovers the original gauge class.

\begin{example}\label{ex:purely-mixed}
The examples of \cite{G3} can be compared by keeping the same
formula for the mixed component and varying the torus. Take
$K=\mathbb Z/2\mathbb Z$ and write the characters additively.
For $T=\Gm$ the $2$-cocycle
\[
 J((a,\varepsilon),(c,\delta))=(-1)^{a\delta}
\]
is trivial on each factor separately. It gives $S_J=2\mathbb Z$
and the nonidentity component interchanges the two cosets.
The radical is $2\mathbb Z\times\{0\}$, so the support is
$\mu_2\times K$.

For $T=(\Gm)^2$, choose $q\in\Ctimes$ of infinite order and let
\[
 J(((a,b),\varepsilon),((c,d),\delta))=q^{ad}(-1)^{a\delta}.
\]
The finite component is again trivial and the mixed component is
still reduction of the first coordinate modulo $2$. This time the
toral pairing $q^{ad-bc}$ has trivial radical, so
Corollary~\ref{cor:kunneth-equivariantization-minimality} gives
minimality on all of $G$. \qed
\end{example}

\end{document}